\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[round]{natbib}
\usepackage{microtype}
\usepackage{hyperref}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}

\definecolor{linkblue}{RGB}{18,69,105}
\definecolor{warm}{RGB}{153,65,18}
\definecolor{pale}{RGB}{236,243,248}
\definecolor{warmpale}{RGB}{251,239,232}
\definecolor{muted}{RGB}{95,103,110}
\hypersetup{
  colorlinks=true,
  citecolor=linkblue,
  linkcolor=linkblue,
  urlcolor=linkblue,
  pdfauthor={Changlong Wu},
  pdftitle={An Exponential Separation Between Stable and Unrestricted Sample Compression}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\HH}{\mathcal{H}}
\newcommand{\grid}{\HH_{M,N}}
\newcommand{\XX}{X_{M,N}}
\newcommand{\Nat}{\mathbb{N}}
\newcommand{\Int}{\mathbb{Z}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\st}{\mathrm{SC}_{\mathrm{stab}}}
\newcommand{\pst}{\mathrm{SC}_{\mathrm{stab}}^{\mathrm{prop}}}
\newcommand{\uc}{\mathrm{UC}}
\newcommand{\VC}{\mathrm{VC}}
\newcommand{\rtd}{\mathrm{RTD}}
\newcommand{\nctd}{\mathrm{NCTD}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lnm}[1]{\texttt{\small #1}}
\newcommand{\bmidx}[1]{\binom{#1}{\lfloor #1/2\rfloor}}
\newcommand{\zeros}{\mathcal{Z}}
\newcommand{\levels}{\mathcal{U}}
\newcommand{\allS}{S_{\mathrm{all}}}
\newcommand{\rnum}{\mathsf{R}}
\newcommand{\ngrid}{N_{\mathrm{grid}}}

\title{An Exponential Separation Between Stable\\ and Unrestricted Sample Compression}
\author{Changlong Wu}
\date{}

\begin{document}
\makeatletter
\begin{center}
  {\LARGE\@title\par}
  \vspace{0.75em}
  {\large\@author\footnotemark\par}
  \smallskip
  University of Arizona
\end{center}
\makeatother
\footnotetext{\textbf{AI contribution and verification.} The author initiated and directed an autonomous run of GPT-6.3 Astra in persistent mode to investigate the classical sample compression conjecture. The model discovered the separation for stable compression. The author evaluated the results and revised the manuscript but has not independently verified every proof detail. The main theorems, including the finite Ramsey reduction, have been checked in Lean~4 (Appendix~\ref{app:lean}).}

\begin{abstract}
A sample compression scheme is \emph{stable} if deleting any subset of the discarded examples leaves the reconstructed predictor unchanged on the entire domain. For every integer \(d\ge1\), we exhibit a finite binary class of VC dimension \(d\) for which every stable scheme must retain \(\Omega(2^{d/2}/d^{1/4})\) examples in the worst case, even with arbitrary side information and possibly improper reconstruction. Without stability, the same class can be compressed to \(O(d)\) unlabeled sample points with no side information. Its recursive and non-clashing teaching dimensions are both \(1\). This answers a question of Hanneke and Shaeiri and rules out every polynomial bound on stable compression in terms of VC dimension.

Our class consists of thresholds on individual coordinates of a finite grid. A finite Ramsey argument gives a subgrid on which predictions depend only on labels and within-coordinate comparisons. We construct overlapping samples and use stability to force one predictor to fit their union. By adjoining translated copies of the retained examples, we can move a query past them without changing its prediction. Repeating these moves connects two points with opposite labels. We formalize the proof in Lean~4.

\end{abstract}

\section{Introduction}\label{sec:intro}

A sample compression scheme summarizes a labeled sample by a small subset of its examples, possibly with a short message. From this record, a decoder must reconstruct a predictor that correctly labels the entire sample \citep{LW}. We require this for every \emph{realizable} sample, meaning one whose labels agree with some predictor in a given class. A scheme is \emph{stable} if deleting any collection of discarded examples and running the scheme again leaves the predictor unchanged everywhere \citep{BHMZ,HK}. How many more examples must a scheme retain to guarantee stability?

Stability gives a generalization bound with no logarithmic penalty in the sample size. To see why, draw \(n+1\) points independently from a distribution on a finite domain and label them by a fixed predictor in the class. Suppose a stable scheme retains at most \(k\) examples. For each observation in turn, train on the other \(n\) observations and predict the omitted label. If the full sample's encoder discarded that example, stability preserves the correct prediction at its location. If an observation occurs more than once, removing one copy leaves the sample set unchanged. Thus at most \(k\) of the \(n+1\) leave-one-out predictions can be wrong. By exchangeability, the expected error on a fresh point after \(n\) training observations is at most \(k/(n+1)\). A separate concentration argument gives an error bound of order \((k+\log(1/\delta))/n\) with probability at least \(1-\delta\), for \(n\ge1\) and \(0<\delta<1\) \citep{BHMZ,HK}.

\begin{samepage}
Consider a binary class of finite VC dimension \(d\ge1\), where \(d\) is the largest number of points on which the class can realize every possible labeling. \citet{Cai} proved that compression without stability always has polynomial size in \(d\), counting both examples and message bits. For stable compression, \citet{BBIM} and \citet{HS} showed that \(\Omega(d^2)\) examples can be necessary. \citet[Open Question~4]{HS} asked whether \(O(d^2)\) examples always suffice when the decoder may output any binary function.

We show that the cost of stability can be exponential in \(d\). For every \(d\ge1\), we construct a finite class of VC dimension \(d\) for which every stable scheme must retain \(\Omega(2^{d/2}/d^{1/4})\) examples in the worst case, even with arbitrary side information. Without stability, \(O(d)\) unlabeled sample points suffice for the same class, with no side information. Our construction uses thresholds on individual coordinates of a finite grid.
\par\end{samepage}

\subsection{Model and main results}\label{sec:model}

Write \(\Nat=\{0,1,\ldots\}\) and \([m]=\{0,\ldots,m-1\}\) for \(m\in\Nat\), so \([0]=\emptyset\). When indexing levels or grid values, intervals such as \([a,b]\) and \((a,b]\) denote sets of integers (with \([a,b]=\emptyset\) if \(a>b\)). We write \(\ind\{P\}\) for the indicator of a statement \(P\) (\(1\) if \(P\) holds and \(0\) otherwise). Logarithms are base two unless indicated otherwise.

Let \(X\) be a domain and \(\HH\) be a nonempty class of functions \(X\to\{0,1\}\). A \emph{sample} is a finite set \(S\subseteq X\times\{0,1\}\) of examples. An example \((x,y)\) is positive if \(y=1\) and negative if \(y=0\). Its location is \(x\), and \(\dom S=\{x\in X:\exists y,\ (x,y)\in S\}\). A predictor \(g:X\to\{0,1\}\) \emph{fits} \(S\) if \(g(x)=y\) for all \((x,y)\in S\). The sample is \emph{realizable} if some \(h\in\HH\) fits it. A \emph{learner} \(\mathcal A\) assigns a predictor \(\mathcal A_S:X\to\{0,1\}\) to each sample \(S\), realizable or not. It is \emph{consistent} if \(\mathcal A_S\) fits \(S\) for every realizable \(S\). All maps are deterministic and treated as total, extended arbitrarily where no condition is imposed; conditions on realizable samples include \(\emptyset\).

\paragraph{Compression, stability, and supports.}
Fix a bound \(k\in\Nat\) and a message alphabet \(\Sigma\); messages carry the side information. A \emph{labeled compression scheme} consists of an encoder \(S\mapsto(K_S,m_S)\) and a decoder \(\rho\) mapping any \emph{record} \((K,m)\), consisting of a sample \(K\) and a message \(m\in\Sigma\), to a predictor on \(X\). For each realizable \(S\) we require \(K_S\subseteq S\), \(|K_S|\le k\), \(m_S\in\Sigma\), and that the reconstructed predictor \(\mathcal A_S=\rho(K_S,m_S)\) fit \(S\). The scheme is \emph{proper} if \(\mathcal A_S\in\HH\) for every realizable \(S\). We allow improper reconstruction unless stated otherwise.

We report the retention bound \(k\) and the message cost separately. For a finite nonempty alphabet the \emph{total size} is \(k+\lceil\log_2|\Sigma|\rceil\). We call compression \emph{unrestricted} when stability is not required. In that setting one must control both costs, since a free message could encode the entire sample.

Following the set version of \citet[Definition~8]{HK} used in \citet[Eq.~(23)]{HS}, a scheme is \emph{stable} if, for every realizable \(S\),
\begin{equation}\label{eq:stability}
  K_S\subseteq U\subseteq S \quad\Longrightarrow\quad \mathcal{A}_U = \mathcal{A}_S \quad\text{on all of }X.
\end{equation}
Every such \(U\) is realizable, and both \(K_U\) and \(m_U\) may differ from \(K_S\) and \(m_S\). For a fixed learner \(\mathcal A\), call \(K\subseteq S\) a \emph{support} of \(\mathcal A\) at \(S\) if \(\mathcal A_U=\mathcal A_S\) for every \(K\subseteq U\subseteq S\). We say that \(\mathcal A\) has supports of size at most \(k\) if every realizable \(S\) has a support \(K\) with \(|K|\le k\). A scheme is stable precisely when its retained set is always a support of the induced learner. We will use two consequences.\par
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
  \item \emph{Side information does not reduce stable size.} For any nonempty \(\Sigma\), a stable scheme retaining at most \(k\) examples exists if and only if some consistent learner has supports of size at most~\(k\). One direction follows from~\eqref{eq:stability}. Conversely, given a consistent learner \(\mathcal A\) with a support \(K_S\) of size at most \(k\) at each realizable \(S\), taking \(U=K_S\) gives \(\mathcal A_{K_S}=\mathcal A_S\), so no message is needed: the encoder outputs \(K_S\) and the decoder returns \(\mathcal A_{K_S}\) (formally, send one fixed symbol in \(\Sigma\) and set \(\rho(K,m)=\mathcal A_K\)). This induces the same learner on all realizable samples, preserving stability and, when applicable, properness \citep{HS}. No scheme exists for \(\Sigma=\emptyset\).
  \item \emph{Cross-containment.} Let \(K\) and \(K'\) be supports of a learner \(\mathcal A\) at \(S\) and \(S'\), respectively. If \(K\subseteq S'\) and \(K'\subseteq S\), their union lies between each support and its sample. Thus
  \begin{equation}\label{eq:cross}
    \mathcal{A}_S = \mathcal{A}_{K\cup K'} = \mathcal{A}_{S'} \quad\text{on all of }X.
  \end{equation}
\end{enumerate}
Let \(\st(\HH)\) and \(\pst(\HH)\) be the least worst-case retention bounds for stable schemes with arbitrary and proper reconstruction, respectively (independent of the choice of nonempty alphabet by item~1), or \(+\infty\) if no finite bound exists.

\paragraph{Unlabeled compression, VC dimension, and teaching.}
A \emph{pure unlabeled} scheme uses a single decoder \(\rho_{\rm u}\) that receives only a finite set of locations, without labels, order, repetitions, or a message. It has size at most \(k\) if, for every realizable \(S\), there exists \(V\subseteq\dom S\) with \(|V|\le k\) such that \(\rho_{\rm u}(V)\) fits \(S\). Write \(\uc(\HH)\) for the least such \(k\), allowing arbitrary reconstruction and imposing no stability condition, or \(+\infty\) if no finite bound exists.

A finite \(Y\subseteq X\) is \emph{shattered} if \(\HH\) realizes all \(2^{|Y|}\) labelings on \(Y\). The VC dimension \(\VC(\HH)\) is the supremum of the sizes of shattered sets \citep{VC}.

Write \(G_h=\{(x,h(x)):x\in X\}\) for the graph of \(h\in\HH\). For finite \(\HH\), a \emph{recursive teaching plan} orders its distinct functions and gives each \(h\) a finite sample \(T_h\subseteq G_h\) that no later function fits. A \emph{non-clashing teaching map} gives each \(h\) a finite sample \(T_h\subseteq G_h\) such that, for any distinct \(h,h'\), at least one fails to fit the other's sample. Write \(\rtd(\HH)\) and \(\nctd(\HH)\) for the respective minima of \(\max_h|T_h|\) \citep{Doliwa,KSZ}.

\begin{table}[!b]
\setlength{\abovecaptionskip}{0pt}
\setlength{\belowcaptionskip}{5pt}
\centering
\caption{Bounds for \(\HH=\grid\) with \(M=b_d\) and sufficiently large \(N\) (Theorem~\ref{thm:main}). The stable lower bound allows arbitrary side information.}\label{tab:summary}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Measure & Quantitative bound & Order in \(d\) \\
\midrule
VC dimension \(\VC\) & \(d\) & \(d\) \\
Teaching dimensions \(\rtd,\ \nctd\) & \(1\) & \(1\) \\
Unrestricted labeled (proper) & \(\le 1\) example, \(\lceil\log_2 M\rceil\) bits & \(\le 1\) example, \(O(d)\) bits \\
Pure unlabeled \(\uc\) & \(d \le \uc \le 80(d+1)\) & \(\Theta(d)\) \\
Stable \(\st\) (improper allowed) & \(\st \ge 2^{d/2}/(144d)^{1/4}\) & \(\Omega(2^{d/2}/d^{1/4})\) \\
Proper stable \(\pst\) & \((M-1)/2 \le \pst \le 2M-1\) & \(\Theta(2^d/\sqrt{d})\) \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{The threshold grid and main results.}
For integers \(M,N\ge1\), let \(\XX=[N]^M\). We index the coordinates by \([M]\) and use the notation \(x=(x_j)_{j\in[M]}\). Define the class of one-sided coordinate thresholds
\begin{equation}\label{eq:grid}
  \grid = \{h_{j,t} : j\in[M],\ t\in\{0,1,\ldots,N\}\},
  \qquad
  h_{j,t}(x) = \ind\{t\le x_j\}.
\end{equation}
The cuts \(0\) and \(N\) give the constant functions \(1\) and \(0\), respectively. Every interior cut depends on exactly its chosen coordinate, and different interior cuts there give different functions. Thus \(|\grid|=2+M(N-1)\). For \(s\in\Nat\), put \(b_s=\bmidx{s}\). This number appears because, on a fixed coordinate, the sets of points labeled \(1\) by \(h_{j,0},\ldots,h_{j,N}\) form a chain under inclusion. On any \(s\) points such a chain contains at most one set of size \(\lfloor s/2\rfloor\). Lemma~\ref{lem:vc} shows that \(b_s\) coordinates also suffice for shattering when \(N\ge s\).

\begin{samepage}
\begin{theorem}[Exponential separation]\label{thm:main}
For every integer \(d\ge1\), set \(M=b_d\). There is a single cutoff \(N_0(d)\ge\max\{d,2\}\) such that for every \(N\ge N_0(d)\), the class \(\HH=\grid\) has \(\VC(\HH)=d\) and the following properties hold simultaneously.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
  \item For every \(k\in\Nat\), if a consistent learner has supports of size at most \(k\), then
  \begin{equation}\label{eq:bounds}
    M \le 2k^2 + k, \qquad M \le 3k^2, \qquad 4^d \le 144\,d\,k^4.
  \end{equation}
  These inequalities apply to every stable scheme retaining at most \(k\) examples, for every message alphabet and without a properness requirement.
  \item \(d \le \uc(\HH) \le 80(d+1)\). For every integer \(\beta\ge0\) with \(M\le 2^\beta\), some unrestricted labeled scheme retains at most one example, has message alphabet \(\{0,1\}^\beta\), and decodes every record into \(\HH\).
  \item \(\rtd(\HH) = \nctd(\HH) = 1\), and \((M-1)/2 \le \pst(\HH) \le 2M-1\).
\end{enumerate}
\end{theorem}
\end{samepage}

Taking fourth roots in~\eqref{eq:bounds} gives \(\st(\HH)\ge 2^{d/2}/(144d)^{1/4}\). Table~\ref{tab:summary} summarizes the bounds on the same class.

\begin{samepage}
Theorem~\ref{thm:main} answers Open Question~4 of \citet{HS} in the negative. The classical conjecture that every binary class admits unrestricted compression of total size \(O(d)\) remains open. Our main argument establishes the following bound directly in terms of \(M\).
\par\end{samepage}\nopagebreak[4]

\begin{theorem}[Grid lower bound]\label{thm:grid}
Let \(M,k\in\Nat\) satisfy \(M>2k^2+k\). There is a cutoff \(\ngrid(M,k)\) such that for every \(N\ge\ngrid(M,k)\), no consistent learner for \(\grid\) has supports of size at most \(k\). In particular, no stable scheme can retain at most \(k\) examples on every realizable sample, regardless of the message alphabet. Equation~\eqref{eq:cutoff} specifies a sufficient cutoff.
\end{theorem}

Theorem~\ref{thm:grid} also covers \(k=0\) and \(k=1\). In Theorem~\ref{thm:main}, a single cutoff works for all \(k\) and all alphabets at the given \(d\), as shown in~\eqref{eq:commoncut}.

\subsection{Related work and the role of partial samples}\label{sec:prior}

\paragraph{Unrestricted compression.}
\citet{LW} introduced sample compression. The classical question asks for a bound linear in VC dimension \citep{FW,Warmuth}. \citet{MY} established a general \(2^{O(d)}\) bound. \citet[Theorem~1.1]{Cai} obtained \(O(d^2\log^2(2d))\) total size. Recent manuscripts report \(O(d^2)\) bounds for labeled compression with side information \citep{HLquad,Li} and for pure unlabeled compression \citep{YH}. See also the overview in \citet[Section~1]{ZRLlen}. Other results give proper labeled schemes of total size \(2^{O(d)}\) \citep{Chernikov} and length-sensitive bounds on finite domains \citep{ZRLlen}.

For our class the labeled upper bound is elementary. A linear pure unlabeled bound then follows from the general conversion of \citet[Lemma~50]{HS} on finite domains. Appendix~\ref{app:pure} gives a direct proof with an explicit constant. It adapts the change-point method to encode the coordinate using comparisons with a single negative example.

\paragraph{Stability, teaching, and partial samples.}
\citet[Definition~14]{BHMZ} require that deleting a discarded example preserve the retained set itself. Iterating this requirement gives~\eqref{eq:stability} for their schemes. For finite classes, \citet{HLorder} study schemes that scan a fixed list of labeled sets and select the first one contained in the sample \citep[see also Proposition~3 of][]{ZRL}. Such a selection is stable because deleting discarded points cannot make an earlier set available. Under the prediction-based condition~\eqref{eq:stability}, \citet{BBIM} and \citet{HS} obtained quadratic lower bounds via non-clashing teaching. To see the reduction, fix a consistent learner \(\mathcal A\) with supports of size at most \(k\) and suppose \(X\) is finite. For each \(h\in\HH\) choose such a support \(T_h\) at \(G_h\). If \(h'\) fits \(T_h\) and \(h\) fits \(T_{h'}\), then \(T_h\subseteq G_{h'}\) and \(T_{h'}\subseteq G_h\). By~\eqref{eq:cross} and consistency on the fully labeled samples \(G_h,G_{h'}\),
\[
     h=\mathcal A_{G_h}=\mathcal A_{G_{h'}}=h'.
\]
Thus the supports form a non-clashing teaching map. As noted by \citet{BBIM}, this reduction already appears in \citet[Theorem~30]{MZ}, a withdrawn preprint.

For any finite \(X_0\subseteq X\), write \(\HH|_{X_0}=\{h|_{X_0}:h\in\HH\}\) and restrict both the samples and the output predictors of \(\mathcal A\) to \(X_0\). Every sample realizable by \(\HH|_{X_0}\) is realizable by \(\HH\), so the same supports work. Consequently, for \(1\le d=\VC(\HH)<\infty\),
\[
  \st(\HH)\ \ge\ p(\HH)
     :=\max_{X_0\subseteq X,\ |X_0|<\infty}\nctd(\HH|_{X_0}).
\]
The maximum exists. Each restriction to a finite domain has VC dimension at most \(d\) and hence recursive teaching dimension \(O(d^2)\) \citep{Hu}. Every recursive plan is non-clashing \citep{KSZ}. Thus the integers in this maximum are bounded, and \(p(\HH)=O(d^2)\). This order is attained in general \citep{BBIM,HS}. The corresponding recursive teaching bound is also sharp \citep{Chen}. A recent note \citep{AFTD} asks whether \(2p(\HH)\) examples suffice for stable compression. Theorem~\ref{thm:main} rules out every polynomial in \(p(\HH)\), since such a bound would be polynomial in \(d\).

Our argument uses partial samples whose sets of locations can differ. One predictor fits their union, so a learner required to work only on these samples and their subsets could return that predictor and retain nothing. The additional constraint comes from the scheme working on \emph{all} realizable samples of a sufficiently large grid. We exploit this requirement to find a subgrid on which the learner depends only on order. Stability on the partial samples is then incompatible with small supports.

\paragraph{Why the grid is large.}
\citet[Theorem~1]{ZRL} obtain the following bound in terms of the Littlestone dimension \(\lambda\), the largest depth of a complete binary instance tree on which the class realizes every root-to-leaf label sequence \citep{Littlestone}. For a class \(\HH\) with \(d=\VC(\HH)\ge1\) and \(\lambda<\infty\), their scheme even preserves the retained set and gives
\[
   \st(\HH)\le C d\,\log_2^2(2+\lambda/d)
\]
for an absolute constant \(C\). Consider a grid with \(M=b_d\), \(d\ge2\) (so \(M\ge2\)), \(\VC(\grid)=d\), and the stable lower bound of Theorem~\ref{thm:main}. Then \(|\grid|=2+M(N-1)\le MN\le 2^dN\) by~\eqref{eq:grid}. Since distinct leaves require distinct functions in the class, \(\lambda\le\log_2|\grid|\le d+\log_2 N\). Dividing the lower bound \(2^{d/2}/(144d)^{1/4}\) from Theorem~\ref{thm:main} by \(Cd\) and taking square roots yields
\[
   \log_2\!\left(3+\frac{\log_2 N}{d}\right)
   \ \ge\ \log_2(2+\lambda/d)
   \ \ge\ c\,\frac{2^{d/4}}{d^{5/8}}
\]
for an absolute \(c>0\). The last lower bound is at least \(2^{c'd}\) for some \(c'>0\) and all large \(d\). Exponentiating twice and decreasing the constant if needed shows that \(N\ge 2^{2^{2^{c''d}}}\) for some \(c''>0\) and all sufficiently large \(d\). Thus a triply exponential side length is necessary, whereas our finite Ramsey argument gives a sufficient cutoff that may be much larger.

\subsection{Overview of the proof}\label{sec:roadmap}

Fix \(M,k\in\Nat\) with \(M>2k^2+k\) and suppose a sufficiently large grid admits a consistent learner with supports of size at most \(k\). Four steps give a contradiction.

\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
  \item \emph{Reduce to comparisons (Section~\ref{sec:order}).} Color each smaller subgrid by the learner's entire prediction table. Finite Ramsey theory gives a family of subgrids with identical tables. Their spare coordinate values let us align any two configurations with matching comparisons, while preserving the support bound.

  \item \emph{Force a common predictor (Section~\ref{sec:rows}).} A parameter vector \(u\) of bounded level sum specifies two different locations \(x^0(u)\) and \(x^1(u)\) with labels \(0\) and \(1\). The two locations agree in at most \(k\) coordinates, and in each remaining coordinate the negative point lies below a wide central gap and the positive point lies above it. The sample \(S_i\) contains the pairs that differ in coordinate \(i\). Any support of size at most \(k\) at \(S_i\) is therefore contained in all but at most \(k^2\) samples. Counting exceptions and applying~\eqref{eq:cross} gives a single support \(R\) at some \(S_{i^*}\) whose predictor \(\mathcal A_R\) fits \emph{every} pair, even those missing from \(S_{i^*}\).

  \item \emph{Move a query past retained values (Section~\ref{sec:shift}).} Moving a query alone can change its comparisons with \(R\). Instead we construct two translated copies \(R^-,R^+\subseteq S_{i^*}\). Both \(R^-\cup R\) and \(R\cup R^+\) contain \(R\), so each induces the same predictor \(\mathcal A_R\). One map takes the first union to the second and moves a query while preserving all comparisons among the sample points and the query. Order invariance then equates the answers of \(\mathcal A_R\) at the two query positions. To preserve the level-sum bound and keep both copies in \(S_{i^*}\), we impose at most \(k\) linear equations on the translation, one per retained example. A counting argument leaves at most \(k\) coordinates in which we cannot move the query toward the central gap.

  \item \emph{Connect opposite labels (Section~\ref{sec:finish}).} Our construction includes a pair agreeing exactly on those immovable coordinates. In each other coordinate, repeated steps move the two query entries into the central gap, where their comparisons with \(R\) coincide. Hence we can switch between the two values without changing the prediction. Switching one coordinate at a time takes the negative point to the positive one, contradicting the fact that \(\mathcal A_R\) fits both.
\end{enumerate}

\section{A finite reduction to comparisons}\label{sec:order}

Throughout this section \(M,N\ge1\) and \(k\ge0\) are integers. Let \(D\) be a finite nonempty linearly ordered set. A coordinate \(j\in[M]\) \emph{separates} a sample \(S\subseteq D^M\times\{0,1\}\) if
\[
        x_j<y_j\qquad\text{for every }(x,0)\in S\text{ and }(y,1)\in S .
\]
Call \(S\) \emph{separated} if some coordinate separates it. A sample missing either label is separated in every coordinate. On \([N]^M\), separation is equivalent to realizability by \(\grid\). Indeed, a fitting threshold gives \(x_j<t\le y_j\) for every negative--positive pair. Conversely, on a separating coordinate take \(t=0\) if there are no negatives, and otherwise take \(t=1+\max\{x_j:(x,0)\in S\}\le N\). On \(D^M\), separated samples play the role of realizable ones: a learner on \(D^M\) is \emph{consistent with supports of size at most \(k\)} if it fits every separated sample and has a support of size at most \(k\) at each of them.

\paragraph{Changing locations.}
For a map \(f\) defined at every location of \(S\), possibly taking values in a different domain, write
\[
       f_{\#}S=\{(f(x),b):(x,b)\in S\}.
\]
Thus \(f_{\#}\) acts on samples by moving their locations and keeping their labels. Fix a separated sample \(S\) and a query \(z\in D^M\), and put \(P=\dom S\cup\{z\}\). A map \(f:P\to D^M\) preserves comparisons on \(P\) if
\begin{equation}\label{eq:cmp}
 x_\ell<y_\ell\quad\Longleftrightarrow\quad f(x)_\ell<f(y)_\ell
 \qquad(x,y\in P,\ \ell\in[M]).
\end{equation}
Testing both orders of each pair shows that \(x_\ell=y_\ell\) if and only if \(f(x)_\ell=f(y)_\ell\). Thus \(f\) is injective on \(P\), and any coordinate separating \(S\) also separates \(f_{\#}S\). We call a learner \emph{order invariant} if for every such \(S,z,f\),
\begin{equation}\label{eq:order}
         \mathcal A_{f_{\#}S}(f(z))=\mathcal A_S(z).
\end{equation}
Only comparisons within each coordinate matter; equivalently, \(f\) may be extended arbitrarily to a total map \(D^M\to D^M\), since neither~\eqref{eq:cmp} nor~\eqref{eq:order} depends on values outside \(P\).

\subsection{Homogeneous subgrids}\label{sec:homogeneous}

For a finite set \(E\), put \(\mathcal P_a(E)=\{W\subseteq E:|W|=a\}\). The Cartesian power \(\mathcal P_q(E)^M\) consists of ordered \(M\)-tuples of \(q\)-element subsets of \(E\), which may overlap. A coloring with at most \(c\) colors is a map to a nonempty palette of size at most \(c\).

For \(a,b\in\Nat\) and \(c\ge1\), write \(\rnum_a(b;c)\) for the least \(n\in\Nat\) with the following property. For every finite \(E\) of size at least \(n\), each coloring of \(\mathcal P_a(E)\) with at most \(c\) colors is constant on \(\mathcal P_a(Y)\) for some \(Y\in\mathcal P_b(E)\). We call such a set \(Y\) \emph{homogeneous}. If \(a>b\), the color condition is vacuous. The finite Ramsey theorem guarantees existence \citep{Ramsey}. Appendix~\ref{app:ramsey} gives a proof with a recursive bound.

\begin{lemma}[Product form of finite Ramsey]\label{lem:product}
Let \(b\ge q\ge1\) and \(c\ge1\). Given a coloring of \(\mathcal P_q([N])^M\) with at most \(c\) colors and \(N\ge\rnum_{Mq}(Mb;c)\), there exist \(b\)-element sets \(Y_0,\ldots,Y_{M-1}\subseteq[N]\) such that all tuples in \(\prod_{\ell\in[M]}\mathcal P_q(Y_\ell)\) have one color.
\end{lemma}

\begin{proof}
Color an \(Mq\)-element set by sorting it, cutting the list into \(M\) successive blocks of size \(q\), and using the given color of that ordered tuple of blocks. Take a homogeneous \(Mb\)-element set and split it in order into blocks \(Y_0,\ldots,Y_{M-1}\) of size \(b\). If \(C_\ell\) is any \(q\)-element subset of \(Y_\ell\) for each \(\ell\in[M]\), then (since every element of \(Y_\ell\) precedes every element of \(Y_{\ell+1}\)) \(\bigcup_\ell C_\ell\) has size \(Mq\), and sorting it recovers precisely the blocks \(C_0,\ldots,C_{M-1}\). All such tuples therefore have the same color.
\end{proof}

\subsection{Transferring the learner}\label{sec:transfer}

Put \(q=|D|\) and define
\begin{equation}\label{eq:ramsey}
 c(M,q)=2^{\,q^M\cdot 3^{\,q^M}},\qquad
 n(M,q)=\rnum_{Mq}\bigl(2Mq\,;c(M,q)\bigr).
\end{equation}

\begin{lemma}[Finite order reduction]\label{lem:order}
Let \(q=|D|\) and \(N\ge n(M,q)\). If there is a consistent learner for \(\grid\) with supports of size at most \(k\), then there is an order-invariant learner on \(D^M\) that fits every separated sample and has a support of size at most \(k\) at each such sample.
\end{lemma}

\begin{proof}
Use the increasing bijection between \(D\) and \([q]\) to work with ranks starting at \(0\). Write \(\mathcal B\) for the given learner on \([N]^M\). We will use one fixed embedding to transfer supports and two auxiliary embeddings to compare predictions.

\paragraph{Coloring by predictions.}
Each tuple \(C=(C_\ell)_{\ell\in[M]}\in\mathcal P_q([N])^M\) defines a map \(\eta_C:[q]^M\to[N]^M\). In coordinate \(\ell\) use the unique increasing bijection from \([q]\) onto \(C_\ell\). Let \(\mathcal F\) consist of the samples on \([q]^M\) assigning at most one label to each location. Color \(C\) by the entire binary table
\[
 \tau_C(S,z)=\mathcal B_{(\eta_C)_{\#}S}\bigl(\eta_C(z)\bigr)
 \qquad(S\in\mathcal F,\ z\in[q]^M).
\]
Each location can be absent, negative, or positive. Thus \(|\mathcal F|=3^{q^M}\) and the table has \(3^{q^M}q^M\) entries. There are at most \(c(M,q)\) colors. Every separated sample belongs to \(\mathcal F\), since opposite labels at the same location preclude separation. The learner is total, so the table includes entries for the remaining samples in \(\mathcal F\) as well. Apply Lemma~\ref{lem:product} with \(b=2q\). We obtain \(2q\)-element sets \(Y_\ell\) and a single table \(\tau\) common to all choices of \(q\) values in each \(Y_\ell\).

\paragraph{One fixed embedding preserves supports.}
Use the lowest \(q\) elements of each \(Y_\ell\) and write \(\eta\) for the resulting embedding. For every sample \(S\) on \([q]^M\), set \(\mathcal A_S(z)=\mathcal B_{\eta_{\#}S}(\eta(z))\). If \(S\) is separated, so is \(\eta_{\#}S\). Hence \(\mathcal A_S\) fits \(S\), and \(\mathcal A_S(z)=\tau(S,z)\) for all \(z\). Given a support \(K'\subseteq\eta_{\#}S\) of size at most \(k\) for \(\mathcal B\), take its preimage
\[
  K=\{(x,b)\in S:(\eta(x),b)\in K'\}.
\]
Injectivity gives \(|K|=|K'|\) and \(\eta_{\#}K=K'\). Whenever \(K\subseteq U\subseteq S\), we have \(K'\subseteq\eta_{\#}U\subseteq\eta_{\#}S\). Thus \(\mathcal B_{\eta_{\#}U}=\mathcal B_{\eta_{\#}S}\) on \([N]^M\), giving \(\mathcal A_U=\mathcal A_S\) on \([q]^M\).

\paragraph{Aligning two placements.}
The common table lets us change the embedding without changing a prediction. We use this freedom to match two placements of the same sample and query. Let \(T\) be a finite labeled set on any domain, let \(z\) be a query there, and put \(P=\dom T\cup\{z\}\). Suppose \(u,v:P\to[q]^M\) give separated samples \(u_{\#}T,v_{\#}T\) and satisfy
\[
 u(x)_\ell<u(y)_\ell\quad\Longleftrightarrow\quad v(x)_\ell<v(y)_\ell
 \qquad(x,y\in P,\ \ell\in[M]).
\]
We will embed the two copies of \([q]^M\) into \([N]^M\) so that \(u(x)\) and \(v(x)\) land at the same point for every \(x\in P\). For each coordinate \(\ell\), the two ranks \(u(x)_\ell\) and \(v(x)_\ell\) can meet at their sum. The sum is at most \(2q-2\), so the \(2q\) positions in \(Y_\ell\) suffice.

To extend this prescription to unused ranks, define for every \(s\in[q]\)
\begin{align*}
 \alpha_\ell(s)&=s+\max\bigl(\{0\}\cup\{v(x)_\ell:x\in P,\ u(x)_\ell\le s\}\bigr),\\
 \beta_\ell(s)&=s+\max\bigl(\{0\}\cup\{u(x)_\ell:x\in P,\ v(x)_\ell\le s\}\bigr).
\end{align*}
Each maximum is nondecreasing and at most \(q-1\), so both maps are strictly increasing into \([2q]\). At \(s=u(x)_\ell\) for any \(x\in P\), the first maximum is \(v(x)_\ell\). Indeed \(x\) attains this value, and every \(y\in P\) with \(u(y)_\ell\le u(x)_\ell\) satisfies \(v(y)_\ell\le v(x)_\ell\), including ties. Interchanging \(u\) and \(v\) proves
\begin{equation}\label{eq:meet}
 \alpha_\ell(u(x)_\ell)=u(x)_\ell+v(x)_\ell=\beta_\ell(v(x)_\ell)
 \qquad(x\in P).
\end{equation}

Let \(\iota_\ell:[2q]\to Y_\ell\) enumerate \(Y_\ell\) in increasing order. Since each \(\iota_\ell\circ\alpha_\ell\) and \(\iota_\ell\circ\beta_\ell\) is the unique increasing bijection from \([q]\) onto its \(q\)-element image in \(Y_\ell\), the resulting embeddings \(\eta_1,\eta_2\) both have table \(\tau\). By~\eqref{eq:meet},
\[
 (\eta_1)_{\#}(u_{\#}T)=(\eta_2)_{\#}(v_{\#}T),
 \qquad \eta_1(u(z))=\eta_2(v(z)).
\]
The original learner \(\mathcal B\) thus receives the same training sample and the same query. The common table gives
\[
 \mathcal A_{u_{\#}T}(u(z))=\tau(u_{\#}T,u(z))
   =\tau(v_{\#}T,v(z))=\mathcal A_{v_{\#}T}(v(z)).
\]
Taking \(T=S\), \(u\) the identity on \(P\), and \(v=f\) as in~\eqref{eq:cmp} proves~\eqref{eq:order}. Transporting the learner back along the increasing bijection from \(D\) to \([q]\) preserves all comparisons and support sizes.
\end{proof}

\section{One support that classifies every pair}\label{sec:rows}

Fix \(M,k\in\Nat\) with \(M>2k^2+k\), so \(M\ge1\) and \(M>k\). For the rest of the proof of Theorem~\ref{thm:grid}, choose
\begin{equation}\label{eq:params}
 H=(M+1)^k+1,\qquad T=kM(3H+1)+1,\qquad L=MT+4H+10 .
\end{equation}
Here \(H\) bounds a single shift, \(T\) counts candidate bands, and \(L\) bounds the sum of levels. Define
\begin{equation}\label{eq:cutoff}
 D=\{-1,0,\ldots,4L-1\},\qquad q=|D|=4L+1,\qquad
 \ngrid(M,k)=n(M,4L+1).
\end{equation}
Suppose a consistent learner with supports of size at most \(k\) exists for \(\grid\) with \(N\ge\ngrid(M,k)\). Lemma~\ref{lem:order} gives an order-invariant learner \(\mathcal A\) on \(D^M\) that fits every separated sample and has such a support there. We derive a contradiction.

\subsection{From parameters to labeled examples}\label{sec:pairs}

We construct \(M\) samples \(S_i\), one for each coordinate \(i\). Each pair of examples will occur in exactly those samples whose coordinate distinguishes its two locations.

\paragraph{Parameters.}
For \(u\in\Nat^M\), let \(\zeros(u)=\{\ell\in[M]:u_\ell=0\}\). We call \(u_\ell\) a \emph{level} and call coordinate \(\ell\) inactive for \(u\) if \(u_\ell=0\), and active otherwise. Define
\[
 \levels=\left\{u\in\Nat^M:\
     \sum_{\ell\in[M]}u_\ell\le L,\quad |\zeros(u)|\le k\right\}.
\]
Each \(u\in\levels\) specifies a pair of locations. Only the resulting labeled examples are presented to the learner.

\paragraph{Locations and labels.}
For an integer level \(0\le p<2L\), set
\begin{equation}\label{eq:entry}
 \bigl(e_0(p),e_1(p)\bigr)=
 \begin{cases}
 (-1,-1) & p=0,\\
 (p,4L-p) & 1\le p<2L .
 \end{cases}
\end{equation}
For \(u\in\levels\) and \(b\in\{0,1\}\), define the location \(x^b(u)\in D^M\) by \(x^b(u)_\ell=e_b(u_\ell)\) for every \(\ell\in[M]\). The paired examples are
\[
 \underbrace{\bigl(x^0(u),0\bigr)}_{\text{negative example}}
 \qquad\text{and}\qquad
 \underbrace{\bigl(x^1(u),1\bigr)}_{\text{positive example}} .
\]
All sample levels are at most \(L\). We allow \(p>L\) in~\eqref{eq:entry} for the queries in Section~\ref{sec:shift}. Inactive coordinates have value \(-1\) in both locations. In every active coordinate the negative location has value in \([1,L]\) and the positive location in \([3L,4L-1]\). Thus the locations agree exactly on \(\zeros(u)\) and are distinct because \(|\zeros(u)|\le k<M\).

\paragraph{The partial samples.}
For \(i\in[M]\), the sample \(S_i\subseteq D^M\times\{0,1\}\) is given by
\begin{equation}\label{eq:Si}
 \boxed{\displaystyle
 S_i=\bigcup_{\substack{u\in\levels\\u_i>0}}
 \left\{\bigl(x^0(u),0\bigr),\ \bigl(x^1(u),1\bigr)\right\}}\, .
\end{equation}
If \((x,0),(y,1)\in S_i\), write \(x=x^0(u)\) and \(y=x^1(u')\) with \(u_i,u'_i>0\). Then
\begin{equation}\label{eq:separate}
   1\le x_i=u_i\le L < 3L\le 4L-u'_i=y_i\le 4L-1 .
\end{equation}
This holds for equal or distinct parameters. Hence \(x\mapsto\ind\{x_i>2L\}\) fits \(S_i\). At level \(0\) the locations tie at \(-1\) in coordinate \(i\), which explains the restriction \(u_i>0\).

\paragraph{An example.}
Take \(M=4\), \(k=1\), and \(u=(2,0,1,3)\in\levels\). The pair consists of
\[
 \bigl((2,-1,1,3),0\bigr),\qquad
 \bigl((4L-2,-1,4L-1,4L-3),1\bigr).
\]
With zero-based indexing, this parameter contributes the pair to \(S_0,S_2,S_3\). Coordinate \(1\) is inactive.

\paragraph{Recovering the levels.}
Let \(\allS=\bigcup_{i\in[M]} S_i\). Every \(u\in\levels\) contributes both examples to \(\allS\), since some \(u_i>0\). For an example \(r=(x,b)\in\allS\), write \(b(r)=b\). Its unique parameter \(u(r)\) is recovered coordinatewise by
\begin{equation}\label{eq:recover}
 u_\ell(r)=
 \begin{cases}
 0 & x_\ell=-1,\\
 x_\ell & x_\ell\ne-1,\ b=0,\\
 4L-x_\ell & x_\ell\ne-1,\ b=1.
 \end{cases}
\end{equation}
Indeed, these formulas undo~\eqref{eq:entry} for each label (since \(1\le u_\ell\le L\) ensures \(u_\ell>-1\) and \(4L-u_\ell\ge 3L>-1\)). In particular,
\begin{equation}\label{eq:member}
  r\in S_j\quad\Longleftrightarrow\quad u_j(r)>0
  \quad\Longleftrightarrow\quad j\notin\zeros(u(r))
  \qquad(r\in\allS).
\end{equation}
In the example above this proves that neither labeled example belongs to \(S_1\). An example omitted for one parameter cannot reappear under a different parameter.

\subsection{Overlap forces common predictions}

\begin{lemma}[Overlap]\label{lem:overlap}
There exist \(i^*\in[M]\) and a support \(R\) of \(\mathcal A\) at \(S_{i^*}\) with \(|R|\le k\) such that
\begin{align}
 \mathcal A_U&=\mathcal A_R
       &&\text{for all }R\subseteq U\subseteq S_{i^*},\label{eq:inter}\\
 \mathcal A_R(x^b(u))&=b
       &&\text{for all }u\in\levels,\ b\in\{0,1\}.\label{eq:every}
\end{align}
In particular, the second assertion holds even if \(u_{i^*}=0\), when neither example of the pair belongs to \(S_{i^*}\).
\end{lemma}

\begin{proof}
For each \(i\in[M]\), fix a support \(R_i\subseteq S_i\) of size at most \(k\). Draw a directed edge \(i\to j\) precisely when \(R_i\not\subseteq S_j\). By~\eqref{eq:member}, the out-neighbors of \(i\) are exactly
\[
   \bigcup_{r\in R_i}\zeros(u(r)).
\]
There are at most \(|R_i|k\le k^2\) such neighbors. Since the total indegree equals the total outdegree, some \(i^*\in[M]\) has indegree at most \(k^2\). Fix this \(i^*\) and let \(R=R_{i^*}\). The support property gives \(\mathcal A_U=\mathcal A_{S_{i^*}}=\mathcal A_R\) whenever \(R\subseteq U\subseteq S_{i^*}\), proving~\eqref{eq:inter}.

Now take any \(u\in\levels\). Exclude the in-neighbors and out-neighbors of \(i^*\) and the coordinates in \(\zeros(u)\). This excludes at most \(2k^2+k<M\) indices. Choose a remaining \(j\in[M]\), possibly \(i^*\) itself. Then \(R\subseteq S_j\), \(R_j\subseteq S_{i^*}\), and \(u_j>0\). By cross-containment~\eqref{eq:cross},
\[
   \mathcal A_R=\mathcal A_{S_{i^*}}
           =\mathcal A_{R\cup R_j}=\mathcal A_{S_j}.
\]
Both examples specified by \(u\) lie in \(S_j\), proving~\eqref{eq:every} by consistency.
\end{proof}

When \(k=0\), every \(S_i\) equals \(\allS\). When \(k\ge1\), no coordinate separates \(\allS\). For each \(i\), the vector with \(u_i=0\) and all other levels equal to \(1\) belongs to \(\levels\) since \(M-1\le L\) and \(k\ge1\). It gives a pair tied at \(i\). In either case, the fixed predictor \(x\mapsto\ind\{\max_{\ell\in[M]} x_\ell>2L\}\) fits \(\allS\). Returning it on every subset of \(\allS\) gives empty supports there. This learner violates order invariance at the empty sample, where all single queries have the same comparison pattern. We next combine order invariance with~\eqref{eq:inter} to contradict~\eqref{eq:every}.

\section{Moving a query without changing its prediction}\label{sec:shift}

Fix \(i^*\) and \(R\) from Lemma~\ref{lem:overlap}. A query that passes a retained value changes its comparisons with \(R\). To preserve comparisons we will move the query and part of the sample together. A difficulty is that increasing a single level may violate the constraint \(\sum_\ell u_\ell(r)\le L\). We keep each sum fixed by imposing one linear equation per retained example.

\subsection{An empty band of levels and bounded shifts}

Each of the at most \(kM\) levels \(u_\ell(r)\) of examples in \(R\) belongs to \([t,t+3H]\) for at most \(3H+1\) integers \(t\). Together they exclude at most \(kM(3H+1)=T-1\) choices. Fix \(t\in\{1,\ldots,T\}\) such that
\begin{equation}\label{eq:gap}
 u_\ell(r)<t\quad\text{or}\quad u_\ell(r)>t+3H
 \qquad(r\in R,\ \ell\in[M]).
\end{equation}
By~\eqref{eq:params}, \(Mt<L\), \(t+3H<L\), and \(L+H<2L<3L-H\). The band in~\eqref{eq:gap} avoids retained \emph{levels}. Later we will also use the central gap \((L,3L)\), which contains no \emph{coordinate value} of any example in \(\allS\).

For \(r\in R\), let \(J_r=\{\ell\in[M]:u_\ell(r)\ge t\}\). Call the level \(u_\ell(r)\) \emph{high} if \(\ell\in J_r\) and \emph{low} otherwise. Every high level exceeds \(t+3H\). Call a coordinate \(j\in[M]\) \emph{movable} if some \(v\in\Int^M\) satisfies
\begin{equation}\label{eq:motion}
 v_j>0,\qquad |v_\ell|\le H\quad(\ell\in[M]),\qquad
 \sum_{\ell\in J_r}v_\ell=0\quad(r\in R).
\end{equation}
A vector satisfying~\eqref{eq:motion} is a \emph{shift for \(j\)}. Its other entries may be negative. If \(J_r=\{j\}\), the equation for \(r\) forces \(v_j=0\), making \(j\) immovable. But for \(M\ge3\), if the only equations have index sets \(\{0,1\}\) and \(\{1,2\}\), the vector \((1,-1,1)\), extended by zeros, moves coordinate \(0\).

\begin{lemma}[Bounded integer shifts]\label{lem:flex}
The set \(B\subseteq[M]\) of immovable coordinates has \(|B|\le k\).
\end{lemma}

\begin{proof}
Assign a digit in \([H]=\{0,\ldots,H-1\}\) to each coordinate of \(B\), and put zero elsewhere. For the resulting vector \(a\in\Int^M\) record the sums \(s(a)=(\sum_{\ell\in J_r}a_\ell)_{r\in R}\). This map is injective. Otherwise choose distinct \(a,a'\) with the same sums, swapping them if necessary so that \(a_j>a'_j\) for some \(j\in B\). The difference \(v=a-a'\) has \(|v_\ell|\le H-1\), vanishing sums, and \(v_j>0\), contradicting \(j\in B\).

Each sum takes at most \(M(H-1)+1\le(M+1)H\) values. Therefore
\[
 H^{|B|}\le ((M+1)H)^{|R|}\le (M+1)^kH^k < H^{k+1},
\]
where the strict inequality follows from \((M+1)^k<H\). As \(H\ge2\), this gives \(|B|\le k\), including when \(R=\emptyset\).
\end{proof}

\subsection{Two translated copies of the support}

Fix a movable \(j\) and a shift \(v\) for \(j\). For each \(r\in R\), translate the high levels in both directions by defining two integer vectors
\[
 u^\pm_\ell(r)=u_\ell(r)\pm\ind\{\ell\in J_r\}\,v_\ell
 \qquad(\ell\in[M]).
\]
Low levels stay in \([0,t-1]\), including every zero. High levels stay above \(t+2H\), since each moves by at most \(H\). Thus the new levels are nonnegative, \(\zeros(u^\pm(r))=\zeros(u(r))\), and \(u^\pm_{i^*}(r)>0\). By~\eqref{eq:motion},
\[
 \sum_{\ell}u^\pm_\ell(r)=\sum_{\ell}u_\ell(r)\pm\sum_{\ell\in J_r}v_\ell
 =\sum_{\ell}u_\ell(r)\le L .
\]
Both vectors therefore belong to \(\levels\). Encode them with the original label \(b(r)\), obtaining two samples
\begin{equation}\label{eq:copies}
 R^\pm=\bigl\{\bigl(x^{b(r)}(u^\pm(r)),b(r)\bigr):r\in R\bigr\}
       \ \subseteq\ S_{i^*}.
\end{equation}
The superscripts \(+\) and \(-\) indicate the direction of translation, independently of the labels.

Neither translated copy is required to contain \(R\), so we cannot invoke the support property directly on the copies. Instead form \(U^-=R^-\cup R\) and \(U^+=R\cup R^+\). Both lie between \(R\) and \(S_{i^*}\). By~\eqref{eq:inter},
\begin{equation}\label{eq:two}
     \mathcal A_{U^-}=\mathcal A_R=\mathcal A_{U^+}
     \quad\text{on }D^M .
\end{equation}
A single forward shift takes \(R^-\) to \(R\) and \(R\) to \(R^+\) (Figure~\ref{fig:two}). We next make this map precise on the locations, including the query. For \(z\in D^M\) and \(\xi\in D\), let \(z[j\leftarrow \xi]\) denote \(z\) with its \(j\)-th entry replaced by \(\xi\).

\begin{figure}[t]
\centering
\resizebox{0.96\linewidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\node[anchor=west,font=\small\bfseries,linkblue] at (0.0,3.12) {(a) Enlarging the support and moving the query};

\fill[rounded corners=3pt,fill=pale] (1.15,2.00) rectangle (4.55,2.64);
\fill[rounded corners=3pt,fill=pale] (2.95,1.06) rectangle (6.35,1.70);
\node[anchor=east,font=\footnotesize,muted] at (1.02,2.32) {before};
\node[anchor=east,font=\footnotesize,muted] at (1.02,1.38) {after};
\node at (1.92,2.32) {\(R^-\)};
\node at (2.82,2.32) {\(\cup\)};
\node[linkblue] at (3.72,2.32) {\(\boldsymbol{R}\)};
\node[linkblue] at (3.72,1.38) {\(\boldsymbol{R}\)};
\node at (4.62,1.38) {\(\cup\)};
\node at (5.52,1.38) {\(R^+\)};
\draw[->,semithick] (2.12,2.10) -- (3.44,1.60) node[midway,below left=-2pt,font=\scriptsize] {\(f_{\#}\)};
\draw[->,semithick] (3.98,2.10) -- (5.26,1.60) node[midway,above right=-2pt,font=\scriptsize] {\(f_{\#}\)};
\draw[linkblue,densely dashed,semithick] (3.72,2.12) -- (3.72,1.60);
\node[font=\footnotesize,linkblue] at (3.72,0.78) {\(\mathcal{A}_{R^-\cup R} = \mathcal{A}_R = \mathcal{A}_{R\cup R^+}\)};

\draw[black!22] (6.85,0.66) -- (6.85,2.86);

\fill[pale] (9.10,1.52) rectangle (12.50,2.16);
\draw[semithick] (7.40,1.84) -- (14.20,1.84);
\foreach \pos/\lbl in {7.75/t, 9.10/L, 12.50/{3L}, 13.85/{4L-t}}{
  \draw (\pos,1.74) -- (\pos,1.94);
  \node[below,font=\footnotesize] at (\pos,1.71) {\(\lbl\)};
}
\draw[->,thick,warm] (7.75,2.12) -- (9.95,2.12) node[midway,above=1pt,font=\scriptsize] {\(+m v_j\)};
\draw[->,thick,warm] (13.85,2.12) -- (11.65,2.12) node[midway,above=1pt,font=\scriptsize] {\(-m v_j\)};
\fill[warm] (9.95,1.84) circle (1.7pt);
\fill[warm] (11.65,1.84) circle (1.7pt);
\node[warm,above,font=\footnotesize] at (9.95,2.24) {\(p_*\)};
\node[warm,above,font=\footnotesize] at (11.65,2.24) {\(4L{-}p_*\)};
\draw[warm,densely dotted,thick] (9.95,1.84) to[bend left=24] (11.65,1.84);
\node[linkblue,font=\scriptsize] at (10.80,1.22) {no value of \(R\)};
\node[font=\footnotesize,muted] at (10.80,0.80) {coordinate \(j\) of query};

\draw[black!18] (0.0,0.44) -- (15.0,0.44);

\node[anchor=west,font=\small\bfseries,linkblue] at (0.0,0.08) {(b) One step on the coordinate values of \(R^-\cup R\) and the query};

\node[anchor=west,font=\footnotesize] at (0.0,-0.82) {\(\ell\neq j\)};
\node[anchor=west,font=\scriptsize,muted] at (0.0,-1.12) {\((c_\ell = t{+}1)\)};
\draw[semithick,black!45] (1.60,-0.94) -- (15.00,-0.94);

\fill[black!12,rounded corners=1.5pt] (1.70,-1.12) rectangle (3.70,-0.76);
\node[font=\scriptsize] at (2.70,-0.94) {\([-1,\,t]\)};
\node[above,font=\scriptsize,muted] at (2.70,-0.74) {fixed};

\fill[pale,draw=linkblue!60,rounded corners=1.5pt] (4.70,-1.12) rectangle (7.25,-0.76);
\node[font=\scriptsize,linkblue] at (5.975,-0.94) {\((t{+}2H,\,L]\)};
\draw[<->,linkblue,semithick] (5.35,-0.62) -- (6.60,-0.62) node[midway,above=-1pt,font=\scriptsize] {shift \(+v_\ell\in[-H,H]\)};

\fill[pale,draw=linkblue!60,rounded corners=1.5pt] (9.00,-1.12) rectangle (11.55,-0.76);
\node[font=\scriptsize,linkblue] at (10.275,-0.94) {\([3L,\,4L{-}t{-}2H)\)};
\draw[<->,linkblue,semithick] (9.65,-0.62) -- (10.90,-0.62) node[midway,above=-1pt,font=\scriptsize] {shift \(-v_\ell\in[-H,H]\)};

\fill[black!12,rounded corners=1.5pt] (12.60,-1.12) rectangle (14.90,-0.76);
\node[font=\scriptsize] at (13.75,-0.94) {\([4L{-}t,\,4L{-}1]\)};
\node[above,font=\scriptsize,muted] at (13.75,-0.74) {fixed};

\draw[warm,dashed] (3.92,-1.24) -- (3.92,-0.62);
\draw[warm,dashed] (12.38,-1.24) -- (12.38,-0.62);
\fill[warm] (3.62,-1.12) circle (1.5pt);
\fill[warm] (12.68,-1.12) circle (1.5pt);
\node[below,font=\scriptsize,warm] at (3.62,-1.14) {\(t\)};
\node[below,font=\scriptsize,warm] at (12.68,-1.14) {\(4L{-}t\)};
\draw[black!35,dotted] (8.125,-1.24) -- (8.125,-0.62);
\node[below,font=\scriptsize,muted] at (8.125,-1.18) {\(2L\)};

\node[anchor=west,font=\footnotesize] at (0.0,-2.06) {\(\ell = j\)};
\node[anchor=west,font=\scriptsize,muted] at (0.0,-2.36) {\((c_j = t)\)};
\draw[semithick,black!45] (1.60,-2.18) -- (15.00,-2.18);

\fill[black!12,rounded corners=1.5pt] (1.70,-2.36) rectangle (3.70,-2.00);
\node[font=\scriptsize] at (2.70,-2.18) {\([-1,\,t{-}1]\)};
\node[above,font=\scriptsize,muted] at (2.70,-1.98) {fixed};

\fill[warmpale,draw=warm!70,rounded corners=1.5pt] (4.12,-2.36) rectangle (7.25,-2.00);
\node[font=\scriptsize,warm] at (5.685,-2.18) {\([t,\,L]\)};
\draw[->,warm,semithick] (5.05,-1.86) -- (6.30,-1.86) node[midway,above=-1pt,font=\scriptsize] {shift \(+v_j>0\)};

\fill[warmpale,draw=warm!70,rounded corners=1.5pt] (9.00,-2.36) rectangle (12.18,-2.00);
\node[font=\scriptsize,warm] at (10.59,-2.18) {\([3L,\,4L{-}t]\)};
\draw[->,warm,semithick] (11.20,-1.86) -- (9.95,-1.86) node[midway,above=-1pt,font=\scriptsize] {shift \(-v_j<0\)};

\fill[black!12,rounded corners=1.5pt] (12.60,-2.36) rectangle (14.90,-2.00);
\node[font=\scriptsize] at (13.75,-2.18) {\([4L{-}t{+}1,\,4L{-}1]\)};
\node[above,font=\scriptsize,muted] at (13.75,-1.98) {fixed};

\draw[warm,dashed] (3.92,-2.48) -- (3.92,-1.86);
\draw[warm,dashed] (12.38,-2.48) -- (12.38,-1.86);
\fill[warm] (4.20,-2.36) circle (1.5pt);
\fill[warm] (12.10,-2.36) circle (1.5pt);
\node[below,font=\scriptsize,warm] at (4.20,-2.38) {\(t\)};
\node[below,font=\scriptsize,warm] at (12.10,-2.38) {\(4L{-}t\)};
\draw[black!35,dotted] (8.125,-2.48) -- (8.125,-1.86);
\node[below,font=\scriptsize,muted] at (8.125,-2.42) {\(2L\)};
\end{tikzpicture}%
}
\caption{(a) The map \(f_{\#}\) takes \(U^-\) to \(U^+\). Both samples induce \(\mathcal A_R\). The horizontal arrows show the total displacement after \(m\) steps, with \(p_*=t+mv_j\) the first level exceeding \(L\). (b) The four intervals on each line cover the coordinate values present in one step. The split level \(c_j=t\) moves the query in coordinate \(j\), while \(c_\ell=t+1\) fixes it elsewhere. The last interval on the lower line is empty when \(t=1\).}
\label{fig:two}
\end{figure}

\begin{lemma}[One step]\label{lem:step}
Let \(j\in[M]\) be movable with shift \(v\). Suppose \(z\in D^M\) satisfies \(z_\ell\in\{-1,t,4L-t\}\) for \(\ell\ne j\). For every integer \(p\in[t,L]\) and \(b\in\{0,1\}\),
\begin{equation}\label{eq:step}
 \mathcal A_R\bigl(z[j\leftarrow e_b(p)]\bigr)
  =\mathcal A_R\bigl(z[j\leftarrow e_b(p+v_j)]\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Write \(z^{\rm in}=z[j\leftarrow e_b(p)]\) and \(z^{\rm out}=z[j\leftarrow e_b(p+v_j)]\). Both queries belong to \(D^M\) since \(0<p<p+v_j\le L+H<2L\). On \(P=\dom U^-\cup\{z^{\rm in}\}\) we will construct a comparison-preserving map \(f\) satisfying \(f_{\#}U^-=U^+\) and \(f(z^{\rm in})=z^{\rm out}\).

\paragraph{The map on levels.}
Every entry \(x_\ell\) of a point \(x\in P\) can be written \(e_a(s)\) with \(a\in\{0,1\}\) and \(0\le s\le L\). Here \(a\) specifies a branch of the encoding. The query has no label, and its branch may vary by coordinate. On the levels present in coordinate \(\ell\) put the \emph{split level} \(c_\ell\) and map \(g_\ell\),
\[
 c_\ell=\begin{cases}t&\ell=j,\\ t+1&\ell\ne j,\end{cases}
 \qquad
 g_\ell(s)=\begin{cases}s&s<c_\ell,\\ s+v_\ell&s\ge c_\ell.\end{cases}
\]
Using \(t\) in coordinate \(j\) moves the query even when \(p=t\). Using \(t+1\) elsewhere fixes each other query level, which is either \(0\) or \(t\).

Each \(g_\ell\) is strictly increasing on the levels present. For \(\ell=j\) this follows from \(v_j>0\). For \(\ell\ne j\), the levels present are at most \(t\) or greater than \(t+2H\), by the bounds on the translated levels above~\eqref{eq:copies}. The first group is fixed. The second group is translated by \(v_\ell\) and remains above \(t+H\). In particular, every \(g_\ell\) fixes \(0\) if present (since \(t\ge1\)) and maps positive levels to positive levels at most \(L+H<2L\).

\paragraph{The map on locations.}
Set
\[
        f(x)_\ell=e_a(g_\ell(s))\qquad\text{if }x_\ell=e_a(s).
\]
The entry \(-1=e_0(0)=e_1(0)\) is fixed under either representation. Every other entry uniquely determines \(a\) and \(s\) (since \(1\le s\le L\) gives \(e_0(s)\le L<3L\le e_1(s)\)). On positive levels below \(2L\), \(e_0\) is strictly increasing with values below \(2L\), while \(e_1\) is strictly decreasing with values above \(2L\). Thus replacing \(s\) by \(g_\ell(s)\) preserves comparisons within each branch, between branches, and with \(-1\). Equal entries are sent to equal entries, so~\eqref{eq:cmp} holds on \(P\).

For every \(r\in R\), the low levels in \(u^-(r)\) and \(u(r)\) are below both split levels \(t\) and \(t+1\), and the high ones are above both. Hence
\[
 g_\ell(u^-_\ell(r))=u_\ell(r),\qquad
 g_\ell(u_\ell(r))=u^+_\ell(r).
\]
It follows that \(f_{\#}R^-=R\), \(f_{\#}R=R^+\), and \(f_{\#}U^-=U^+\). The choice of split levels gives \(f(z^{\rm in})=z^{\rm out}\). These statements hold even if \(z^{\rm in}\in\dom U^-\), since we used a single map on \(P\). Now \(U^-\) is separated as a subset of \(S_{i^*}\). Applying~\eqref{eq:two}, then~\eqref{eq:order}, then~\eqref{eq:two} again yields
\[
 \mathcal A_R(z^{\rm in})=\mathcal A_{U^-}(z^{\rm in})=\mathcal A_{U^+}(z^{\rm out})=\mathcal A_R(z^{\rm out}).
 \qedhere
\]
\end{proof}

\subsection{Connecting two oppositely labeled locations}\label{sec:finish}

\begin{lemma}[Switching one coordinate]\label{lem:flip}
Let \(j\in[M]\) be movable and \(z\in D^M\) satisfy \(z_\ell\in\{-1,t,{4L-t}\}\) for every \(\ell\ne j\). Then
\begin{equation}\label{eq:flip}
  \mathcal A_R(z[j\leftarrow t])=\mathcal A_R(z[j\leftarrow 4L-t]).
\end{equation}
\end{lemma}

\begin{proof}
Choose a shift \(v\) for \(j\). Since \(v_j>0\), there is a least \(m\ge1\) with \(p_*=t+mv_j>L\). Every starting level \(t,t+v_j,\ldots,t+(m-1)v_j\) lies in \([t,L]\). Apply Lemma~\ref{lem:step} \(m\) times for each choice of \(b\) to obtain
\begin{align*}
 \mathcal A_R(z[j\leftarrow t])&=\mathcal A_R(z[j\leftarrow p_*]),\\
 \mathcal A_R(z[j\leftarrow 4L-t])&=\mathcal A_R(z[j\leftarrow 4L-p_*]).
\end{align*}
Each application uses the same two samples \(U^-\) and \(U^+\). Only the query moves cumulatively. In particular, the proof never translates the support by \(mv\), and intermediate queries need not be locations of examples in \(\allS\).

By minimality of \(m\) and \(v_j\le H\),
\[
 L<p_*\le L+H<2L<3L-H\le 4L-p_*<3L .
\]
Both final query values lie in the central gap \((L,3L)\), where no \(j\)-th coordinate of a point in \(\dom R\) lies. Neither final query belongs to \(\dom R\). On \(\dom R\) together with the first final query, fix all locations in \(\dom R\) and send the first query to the second. This preserves every comparison, since the two values have identical comparisons with all retained values and all other coordinates stay fixed. Since \(R\subseteq S_{i^*}\) is separated, equation~\eqref{eq:order} equates the two right-hand sides above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grid}]
Let \(B\) be the set of immovable coordinates from Lemma~\ref{lem:flex}. Choose a single parameter \(u^*\in\Nat^M\) by setting \(u^*_\ell=0\) on \(B\) and \(u^*_\ell=t\) elsewhere. Then \(|\zeros(u^*)|=|B|\le k\) and \(\sum_\ell u^*_\ell\le Mt<L\), so \(u^*\in\levels\). The two locations agree on \(B\), taking the value \(-1\) there. In every other coordinate they equal \(t\) and \(4L-t\), respectively. There is at least one such coordinate since \(k<M\).

Start at \(x^0(u^*)\) and switch the coordinates outside \(B\) one at a time from \(t\) to \(4L-t\). The other coordinates always belong to \(\{-1,t,4L-t\}\), so Lemma~\ref{lem:flip} preserves the prediction at every switch. Each coordinate may use a different shift, with \(R,t\) fixed throughout. Thus
\[
   0=\mathcal A_R(x^0(u^*))=\mathcal A_R(x^1(u^*))=1,
\]
where the outer equalities follow from~\eqref{eq:every}. The possibility \(i^*\in B\) explains why we needed that conclusion even for pairs absent from \(S_{i^*}\). This contradiction proves the grid lower bound.
\end{proof}

\section{Remaining properties of the threshold grid}\label{sec:benchmarks}

The following properties complete the comparison. Appendices~\ref{app:vc} and~\ref{app:teachprop} give their proofs. The first is a finite-grid version of the dimension calculation of \citet{Gey}.

\begin{lemma}[Shattering]\label{lem:vc}
For \(M,N\ge1\) and \(s\in\Nat\) with \(s\le N\), the class \(\grid\) shatters a set of \(s\) points if and only if \(b_s\le M\). The necessity of \(b_s\le M\) holds even when \(s>N\).
\end{lemma}

\begin{proposition}[Teaching]\label{prop:teaching}
For \(M,N\ge1\), \(\rtd(\grid)=\nctd(\grid)=1\).
\end{proposition}

\begin{proposition}[Proper stability]\label{prop:prop}
For \(M\ge1\) and \(N\ge2\), \((M-1)/2\le\pst(\grid)\le 2M-1\).
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix \(d\ge1\) and \(M=b_d\). Since \(b_1<b_2<\cdots\) (Appendix~\ref{app:rate}), Lemma~\ref{lem:vc} gives \(\VC(\grid)=d\) for \(N\ge d\). Indeed, the sufficient condition applies at \(d\), and the necessary condition excludes every larger size, regardless of \(N\).

Let \(k_0\in\Nat\) be the largest integer with \(2k_0^2+k_0<M\). Such an integer exists since \(0\) qualifies and every qualifying integer is less than \(M\). Apply Theorem~\ref{thm:grid} once, at \(k_0\). With \(\ngrid\) from~\eqref{eq:cutoff}, set
\begin{equation}\label{eq:commoncut}
 N_0(d)=\max\{\ngrid(M,k_0),d,2\}.
\end{equation}

For \(N\ge N_0(d)\), any consistent learner with supports of size at most \(k\) must have \(k>k_0\), since otherwise it would also work at \(k_0\). Thus \(M\le2k^2+k\). This forces \(k\ge1\) and gives \(M\le3k^2\). This argument requires no monotonicity of the cutoff in \(k\). The estimate in Appendix~\ref{app:rate} gives
\[
  4^d\le16d\,b_d^2=16d\,M^2\le144d\,k^4 .
\]
Every stable scheme induces such a learner. This proves item~1 for all \(k\) and all alphabets simultaneously. Item~2 follows from the labeled construction in Appendix~\ref{app:rate} and Proposition~\ref{prop:pure}, since \(b_d\le2^d\). Propositions~\ref{prop:teaching} and~\ref{prop:prop} give item~3.
\end{proof}

\section{Discussion}\label{sec:discussion}

Thresholds on a fixed coordinate admit stable compression with one example, by retaining a negative example with the largest value on that coordinate if one exists. Theorem~\ref{thm:grid} and the same argument with \(k_0\) show that the union over \(M\) coordinates requires at least \(\sqrt{M/3}\) examples for each \(M\ge1\) and all sufficiently large \(N\).

The same picture holds when \(M\) lies between successive central binomial coefficients. Choose the unique \(d\ge1\) with \(b_d\le M<b_{d+1}\). For \(N\ge d\), Lemma~\ref{lem:vc} gives VC dimension \(d\). Pascal's identity gives \(b_{s+1}\le2b_s\), hence \(M<b_{d+1}\le 2^d\). Since \(b_d=\Theta(2^d/\sqrt d)\) by Appendix~\ref{app:rate}, we have \(d=\Theta(\log(2M))\). Thus the pure unlabeled size is also \(\Theta(\log(2M))\) by Proposition~\ref{prop:pure}, while both teaching dimensions equal \(1\).

Two questions remain. On these grids, can allowing improper reconstruction reduce the stable size to \(o(M)\) uniformly over all side lengths \(N\)? More generally, does any function of VC dimension alone bound stable compression across all finite binary classes? Our result excludes every polynomial candidate.

\section*{Use of AI tools}
In addition to the autonomous discovery described on the first page, OpenAI Codex contributed to developing the mathematical arguments, including the finite Ramsey reduction, the integer shifts and the unlabeled encoding, writing and checking the Lean formalization, reviewing the literature, and drafting and revising the manuscript.

\clearpage
\appendix

\section{Auxiliary properties of the threshold grid}\label{app:aux}

\subsection{Growth rate, the labeled scheme, and the unlabeled lower bound}\label{app:rate}

\paragraph{Size of the middle layer.}
Pascal's identity gives \(b_{2n}=2b_{2n-1}\) and \(b_{2n+1}=b_{2n}+\binom{2n}{n-1}\) for \(n\ge1\). Since \(0<\binom{2n}{n-1}\le b_{2n}\), we have \(b_1<b_2<\cdots\) and \(b_{s+1}\le2b_s\) for \(s\ge1\). Since \(b_1=1\), we have \(b_{s+1}\le2^s\) for \(s\ge0\). We will use the two estimates
\[
       4^d\le16d\,b_d^2,\qquad d\,b_d^2\le4^d \qquad(d\ge1).
\]
To prove them, put \(c_n=\binom{2n}{n}\). We claim that
\[
       (2n+1)c_n^2\le 4^{2n}\le4n\,c_n^2 \qquad(n\ge1).
\]
At \(n=1\) this reads \(12\le16\le16\). Since \(c_{n+1}/c_n=2(2n+1)/(n+1)\), the three terms grow from \(n\) to \(n+1\) by factors
\[
  \frac{4(2n+1)(2n+3)}{(n+1)^2}<16,\qquad
  16,\qquad
  \frac{4(2n+1)^2}{n(n+1)}>16,
\]
respectively. This proves the claim by induction. For \(d\ge2\), let \(n=\lfloor d/2\rfloor\), so \(c_n\le b_d\le 2^{d-2n}c_n\). Hence
\[
  4^d\le4\cdot4^{2n}\le16n c_n^2\le16d\,b_d^2,\qquad
  d\,b_d^2\le (2n+1)4^{d-2n}c_n^2\le4^d .
\]
Both estimates hold directly at \(d=1\). In particular \(b_d=\Theta(2^d/\sqrt d)\).

\paragraph{One labeled example and a coordinate.}
Let \(M,N\ge1\). For \(\beta\in\Nat\) with \(M\le 2^\beta\), fix an injection from \([M]\) into \(\{0,1\}^\beta\). Decode each assigned word to its coordinate \(j\), and assign unused words to coordinate \(0\). Given a word and any retained set \(K\), return \(h_{j,t}\) with
\[
  t=\max\bigl(\{0\}\cup\{x_j+1:(x,y)\in K\}\bigr).
\]
This defines a proper output for every record, since the cut is in \(\{0,\ldots,N\}\). On a realizable sample \(S\), send the code of a separating coordinate \(j\). If there is a negative example, retain one maximizing \(x_j\) among the negatives. Every negative then lies below \(t\), and every positive has \(j\)-th coordinate at least \(t\). If there are no negatives, retain nothing, giving \(t=0\).

\paragraph{Unlabeled lower bound.}
On a shattered set \(Y\) of size \(d\), the \(2^d\) labelings require pairwise distinct inputs \(V\subseteq Y\) to the decoder \(\rho_{\rm u}\). Only \(2^d-1\) subsets have size below \(d\), so \(\uc(\grid)\ge d\).

\subsection{Shattering (proof of Lemma~\ref{lem:vc})}\label{app:vc}

\begin{proof}[Proof of Lemma~\ref{lem:vc}]
For \(s=0\) the empty set is shattered and \(b_0=1\le M\). Suppose \(s\ge1\). For necessity, suppose a grid of side length \(N\) shatters a set of \(s\) points. For each coordinate \(j\), the sets of points labeled \(1\) by \(h_{j,0},\ldots,h_{j,N}\) form a chain under inclusion, so the \(M\) coordinates give \(M\) chains, each containing at most one set of size \(\lfloor s/2\rfloor\). Shattering requires all \(b_s=\bmidx{s}\) such sets. Hence \(b_s\le M\).

For sufficiency, assume \(b_s\le M\) and \(N\ge s\). We first partition the power set \(2^{[s]}\) into at most \(b_s\) chains. Let \(\Gamma\) be a set of \(b_s\) fresh ``start'' symbols, and form a bipartite graph with left side \(2^{[s]}\) and right side \(2^{[s]}\sqcup\Gamma\), joining each \(C\subseteq[s]\) to every strict subset \(C'\subsetneq C\) and to every symbol in \(\Gamma\). For any nonempty \(\mathcal{S}\subseteq 2^{[s]}\), all non-maximal members of \(\mathcal{S}\) and all \(b_s\) elements of \(\Gamma\) lie in the neighborhood of \(\mathcal{S}\). The inclusion-maximal members of \(\mathcal S\) form an antichain of size at most \(b_s\) by Sperner's theorem \citep{Sperner}, so the neighborhood has size at least \((|\mathcal{S}|-b_s)+b_s=|\mathcal{S}|\).

Hall's marriage theorem \citep{Hall} yields an injection \(\pi:2^{[s]}\to 2^{[s]}\sqcup\Gamma\) with \(\pi(C)\subsetneq C\) or \(\pi(C)\in\Gamma\) for each \(C\). Starting at any \(C\), follow \(\pi\) until reaching a symbol in \(\Gamma\). Each step between subsets strictly decreases cardinality, so this process terminates. Since each vertex has at most one preimage, tracing the steps backward from any symbol gives a single chain. The nonempty chains partition \(2^{[s]}\).

We now construct \(s\) points \(x^{(0)},\ldots,x^{(s-1)}\). Assign each nonempty chain to a distinct coordinate, which is possible since \(b_s\le M\). For the chain \(\mathcal C_j\) assigned to coordinate \(j\), define the score
\[
 \mathrm{sc}_j(i)=|\{C\in\mathcal C_j:i\in C\}| \quad(i\in[s]).
\]
If \(C\in\mathcal C_j\), \(i\in C\), and \(i'\notin C\), every set in the chain containing \(i'\) strictly contains \(C\), so it contains \(i\) as well. The set \(C\) itself contributes to the score of \(i\) alone. Thus \(\mathrm{sc}_j(i)>\mathrm{sc}_j(i')\).

The score itself might be too large for the grid, so replace it by the number of strictly smaller scores, counting indices. Set
\[
 x^{(i)}_j=\big|\{i'\in[s]:\mathrm{sc}_j(i')<\mathrm{sc}_j(i)\}\big|\in[s]\subseteq[N]
\]
and use \(0\) on unassigned coordinates. This replacement preserves strict inequalities. Every nonempty \(C\subseteq[s]\) is realized on the indexed points by \(h_{j,t}\), where \(j\) carries the chain containing \(C\) and \(t=\min_{i\in C}x^{(i)}_j\). The cut \(h_{0,N}\) realizes the empty set. In particular, every singleton is realized, forcing the points to be distinct.
\end{proof}

\subsection{Teaching dimensions and proper stability}\label{app:teachprop}

\begin{proof}[Proof of Proposition~\ref{prop:teaching}]
Use one representation of each function. Take \(h_{0,N}\) for constant \(0\), all thresholds \(h_{j,t}\) with \(j\in[M]\) and \(1\le t\le N-1\), and \(h_{0,0}\) for constant \(1\). Each interior threshold depends on exactly its own coordinate, and distinct cuts there give distinct functions. Order the list by nonincreasing \(t\), breaking ties arbitrarily.

For \(t\ge1\), teach \(h_{j,t}\) with the single negative example at \(x_j=t-1\), \(x_\ell=N-1\) for \(\ell\ne j\). A strictly later function \(h_{j',t'}\) has \(t'\le t\) and \(t'\le N-1\). If \(j'=j\), distinctness gives \(t'\le t-1=x_j\). If \(j'\ne j\), then \(t'\le N-1=x_{j'}\). In both cases it predicts \(1\). Give the last function the empty sample \(\emptyset\). For each pair of distinct functions the later one fails to fit the earlier one's teaching sample, so this plan is also non-clashing. Neither dimension can be \(0\) because both constants fit \(\emptyset\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:prop}]
\emph{Lower bound.} For \(M=1\) the bound \(0\) is trivial. Assume \(M\ge2\). Let \(p=(1,\ldots,1)\in[N]^M\), and let \(q^{(j)}\in[N]^M\) have \(1\) at coordinate \(j\) and \(0\) elsewhere. For each \(i\in[M]\), set \(D_i=\{(p,1)\}\cup\{(q^{(j)},0):j\neq i\}\). Then \(h_{i,1}\) fits \(D_i\). Any threshold \(h_{j,t}\) fitting \(D_i\) must have \(t\le p_j=1\), which rules out \(j\neq i\) since \(h_{j,t}(q^{(j)})=\ind\{t\le1\}=1\). Hence \(j=i\) and \(h_{j,t}(q^{(i)})=1\).

Now let \(\mathcal{A}\) be the learner induced by a proper stable scheme retaining at most \(k\) examples. Then \(\mathcal{A}_{D_i}(q^{(i)})=1\). Let \(K_i\) be a support of \(\mathcal{A}\) at \(D_i\) with \(|K_i|\le k\). For distinct \(i,j\), we have \(\mathcal{A}_{D_i}(q^{(i)})=1\neq 0=\mathcal{A}_{D_j}(q^{(i)})\), while \(D_i\setminus D_j=\{(q^{(j)},0)\}\) and \(D_j\setminus D_i=\{(q^{(i)},0)\}\). By cross-containment~\eqref{eq:cross}, either \((q^{(j)},0)\in K_i\) or \((q^{(i)},0)\in K_j\). Each retained negative \((q^{(j)},0)\) in \(K_i\) accounts only for the pair \(\{i,j\}\). Summing over all \(\binom{M}{2}\) unordered pairs gives \(Mk\ge\sum_i|K_i|\ge\binom{M}{2}\), so \(k\ge(M-1)/2\).

\emph{Upper bound.} For a realizable sample \(S\), let \(j\in[M]\) be the smallest coordinate separating \(S\). Give an example \((x,y)\) value \(x_j+1\) if \(y=0\) and value \(0\) otherwise. Let \(t\) be the maximum value on \(S\), with \(t=0\) for the empty sample. Define \(\mathcal A_S=h_{j,t}\). As in Appendix~\ref{app:rate}, this cut fits \(S\).

For each \(i<j\), retain a pair \((x^-,0),(x^+,1)\) with \(x^+_i\le x^-_i\), which exists because \(i\) does not separate \(S\). If \(S\ne\emptyset\), also retain one example attaining the maximum value. The resulting set \(K_S\) has size at most \(2(M-1)+1=2M-1\). Every \(U\) with \(K_S\subseteq U\subseteq S\) still excludes every earlier coordinate and is separated by \(j\). Its maximum value is still \(t\). Thus the predictor stays equal to \(h_{j,t}\), so \(K_S\) is a support. The equivalence in Section~\ref{sec:model} gives a proper stable scheme.
\end{proof}

\subsection{A pure unlabeled compression scheme}\label{app:pure}

\begin{proposition}\label{prop:pure}
Let \(M,N\ge1\) and suppose \(\VC(\grid)=d\) with \(1\le M\le 2^d\). Then \(d\le\uc(\grid)\le 80(d+1)\).
\end{proposition}

The lower bound follows from the counting argument in Appendix~\ref{app:rate}. For the upper bound, we specialize the change-point method of \citet[Lemma~50]{HS}. Fix a total order on the grid and read the sample in this order, starting with previous label \(0\). A \emph{change point} is a location where the label changes. The parity of the number of changes up to any sample location gives its label. If there are few changes, it suffices to retain their locations.

If there are many changes, we will instead encode a separating coordinate \(j\) and the location \(a\) of a negative example maximizing \(a_j\). The decoder has to recognize this second case from the unlabeled set alone. We force it by making the parity rule give an unrealizable labeling on \(d+1\) selected points. To encode \(j\), we then select one point from each of several pairs of consecutive change points. A table maps comparisons of the selected points with \(a\) back to \(j\).

\paragraph{A universal coordinate-decoding table.}
In this subsection only, \(r=d+1\) and \(q=18r\) denote the numbers of triples and pairs used in the encoding. The grid is nonempty and \(\grid\) contains both constant functions, so \(d\ge1\) and \(r\ge2\). Let \(\mathcal{K}=(\{0,1\}^M)^q\). An \emph{array} \(\Lambda=(\Lambda_{i,0},\Lambda_{i,1})_{i\in[q]}\) consists of two vectors \(\Lambda_{i,0},\Lambda_{i,1}\in\{0,1\}^M\) in each slot \(i\in[q]\), and each \(w\in\{0,1\}^q\) selects the word \(\Lambda[w]=(\Lambda_{i,w_i})_{i\in[q]}\in\mathcal{K}\). The map \(w\mapsto\Lambda[w]\) is injective exactly when \(\Lambda_{i,0}\neq\Lambda_{i,1}\) for every \(i\in[q]\). We then call \(\Lambda\) \emph{non-degenerate}.

\begin{lemma}[Coordinate table]\label{lem:table}
There exists \(F:\mathcal{K}\to[M]\) such that for every non-degenerate array \(\Lambda\) and every \(j\in[M]\), some \(w\in\{0,1\}^q\) satisfies \(F(\Lambda[w])=j\).
\end{lemma}

\begin{proof}
Fix a non-degenerate array \(\Lambda\) and \(j\in[M]\). A table \(F:\mathcal K\to[M]\) fails for this pair if \(F(\Lambda[w])\ne j\) for every \(w\). On each of the \(2^q\) distinct words \(\Lambda[w]\), a failing table has \(M-1\) choices of output. All other entries are free, so the fraction of all \(M^{|\mathcal K|}\) tables that fail is \(((M-1)/M)^{2^q}\). We have \(2(M-1)^M\le M^M\), directly for \(M=1\) and by the first two terms of the binomial expansion of \(((M-1)+1)^M\) for \(M\ge2\). Put \(\kappa=2Mq+d+1\). Since \(M\le 2^d\) and \(d+1\le 2^d\),
\[
  M\kappa = M(36M+1)(d+1) \le 37\cdot 2^{2d}(d+1) \le 2^{3d+6} \le 2^{18(d+1)} = 2^q,
\]
so the fraction of failing tables is at most \(((M-1)/M)^{M\kappa}\le 2^{-\kappa}\). Each array specifies \(2Mq\) bits. Thus there are at most \(2^{2Mq}M<2^\kappa\) pairs \((\Lambda,j)\), so the union bound makes the fraction of tables failing for at least one pair strictly less than \(1\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pure}]
\emph{The decoder.}
Fix \(F\) from Lemma~\ref{lem:table} and denote the fixed total order on \(\XX\) by \(\preceq\) (writing \(x\prec y\) when \(x\preceq y\) and \(x\ne y\)). For any \(V\subseteq\XX\), put \(\mathrm{rk}_V(x)=|\{v\in V:v\preceq x\}|\) and \(P_V(x)=\mathrm{rk}_V(x)\bmod 2\in\{0,1\}\). Listing \(V\) as \(v_1\prec\cdots\prec v_s\) (with \(s=|V|\)), we have \(\mathrm{rk}_V(v_m)=m\). Thus positions in this list start at \(1\), whereas slots \(i\in[q]\) start at \(0\). The decoder \(\rho_{\rm u}\) first tests whether the parity labels on \(V\) are realizable.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
  \item \emph{Parity mode.} If some \(h\in\grid\) agrees with \(P_V\) on \(V\), return \(P_V\) on the entire grid. This predictor need not itself lie in \(\grid\).
  \item \emph{Table mode.} If parity mode fails, take \(a=v_1\) when \(|V|=1+2r+q\), and \(a=v_{2+2r+q}\) when \(|V|=2+2r+q\). For all other sizes return the constant \(0\). For either of the two specified sizes, let \(p_i=v_{2r+i+2}\) for \(i\in[q]\), compute
  \begin{equation}\label{eq:decode}
    \chi_a(x) = \big(\ind\{x_\ell>a_\ell\}\big)_{\ell\in[M]}\in\{0,1\}^M,
    \qquad
    \widehat j = F\big((\chi_a(p_i))_{i\in[q]}\big),
  \end{equation}
  and return \(x\mapsto\ind\{x_{\widehat j}>a_{\widehat j}\}\).
\end{enumerate}

\emph{The encoder.}
Given a realizable sample \(S\), scan \(\dom S\) in increasing order under \(\preceq\), starting with previous label \(0\), and let \(Z=\{z_1\prec\cdots\prec z_m\}\subseteq\dom S\) be the set of change points, the locations whose label differs from the previous one. The parity of the count increases modulo two exactly when the label changes. Thus \(P_Z\) fits \(S\), and the labels at the change points alternate \(1,0,1,0,\ldots\,\).

If \(m\le 80r\), output \(V=Z\). Since a realizing threshold agrees with \(P_Z\) on \(Z\), the decoder uses parity mode and returns \(P_Z\) (including for \(S=\emptyset\)).

Suppose now that \(m>80r\). Both labels occur. Pick a separating coordinate \(j\) and a negative \((a,0)\in S\) maximizing \(a_j\), so the \(j\)-th bit of \(\chi_a(x)\) equals \(y\) for every \((x,y)\in S\). Set \(n=3r+2q=39r\), so \(m>80r>78r+1=2n+1\). Choose a block of \(n\) consecutive change points strictly to one side of \(a\) as follows (Figure~\ref{fig:packet}). We will select only some of the block's points.
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
  \item \emph{Case 1 (\(z_{n+1}\prec a\)).} Include the extra prefix point \(z_1\), take the consecutive block \(z_2\prec\cdots\prec z_{n+1}\) of length \(n\), and include \(a\) as the suffix.
  \item \emph{Case 2 (\(a\preceq z_{n+1}\)).} Include \(a\) as the prefix, take the consecutive block \(z_{n+2}\prec\cdots\prec z_{2n+1}\) of length \(n\), and use no suffix (since \(a\preceq z_{n+1}\prec z_{n+2}\), this stays strictly ordered even if \(a\in Z\)).
\end{itemize}

\begin{figure}[t]
\centering
\resizebox{0.92\linewidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\node[anchor=east] at (0.0,1.20) {Case 1 (\(z_{n+1}\prec a\))};
\fill[black!12,rounded corners=2pt] (0.15,0.84) rectangle (1.20,1.56);
\node at (0.675,1.20) {\(z_1\)};
\fill[pale,draw=linkblue!60,rounded corners=2pt] (1.35,0.84) rectangle (5.15,1.56);
\node[linkblue,align=center,font=\scriptsize] at (3.25,1.20) {\(2r\) points from \(r\) triples\\[-1pt](force table mode)};
\fill[pale,draw=linkblue!60,rounded corners=2pt] (5.30,0.84) rectangle (9.20,1.56);
\node[linkblue,align=center,font=\scriptsize] at (7.25,1.20) {\(p_0,\ldots,p_{q-1}\)\\[-1pt](one per pair)};
\fill[warmpale,draw=warm!70,rounded corners=2pt] (9.35,0.84) rectangle (10.35,1.56);
\node[warm] at (9.85,1.20) {\(a\)};
\node[anchor=west,muted,font=\scriptsize] at (10.50,1.20) {\(|V|=2{+}2r{+}q\)};

\node[anchor=east] at (0.0,0.18) {Case 2 (\(a\preceq z_{n+1}\))};
\fill[warmpale,draw=warm!70,rounded corners=2pt] (0.15,-0.18) rectangle (1.20,0.54);
\node[warm] at (0.675,0.18) {\(a\)};
\fill[pale,draw=linkblue!60,rounded corners=2pt] (1.35,-0.18) rectangle (5.15,0.54);
\node[linkblue,align=center,font=\scriptsize] at (3.25,0.18) {\(2r\) points from \(r\) triples\\[-1pt](force table mode)};
\fill[pale,draw=linkblue!60,rounded corners=2pt] (5.30,-0.18) rectangle (9.20,0.54);
\node[linkblue,align=center,font=\scriptsize] at (7.25,0.18) {\(p_0,\ldots,p_{q-1}\)\\[-1pt](one per pair)};
\node[anchor=west,muted,font=\scriptsize] at (10.50,0.18) {\(|V|=1{+}2r{+}q\)};

\draw[decorate,decoration={brace,mirror,amplitude=4pt},muted] (0.15,-0.26) -- (1.20,-0.26) node[midway,below=4pt,font=\scriptsize] {rank \(1\)};
\draw[decorate,decoration={brace,mirror,amplitude=4pt},muted] (1.35,-0.26) -- (5.15,-0.26) node[midway,below=4pt,font=\scriptsize] {ranks \(2,\ldots,2r{+}1\)};
\draw[decorate,decoration={brace,mirror,amplitude=4pt},muted] (5.30,-0.26) -- (9.20,-0.26) node[midway,below=4pt,font=\scriptsize] {ranks \(2r{+}2,\ldots,2r{+}q{+}1\)};
\draw[decorate,decoration={brace,mirror,amplitude=4pt},muted] (9.35,0.76) -- (10.35,0.76) node[midway,below=4pt,font=\scriptsize] {last};
\end{tikzpicture}%
}
\caption{Sorted locations in \(V\) for \(|Z|>80r\). The extra point \(z_1\) in Case~1 signals by \(|V|\) that \(a\) is last; points selected from triples and pairs occupy the same ranks in both cases.}
\label{fig:packet}
\end{figure}

\emph{Forcing table mode.} Split the first \(3r\) points of the block into consecutive triples \((y_i^-,y_i,y_i^+)\), \(i\in[r]\). Because \(r=d+1>\VC(\grid)\), some \(\sigma\in\{0,1\}^r\) is not realized by \(\grid\) on \((y_0,\ldots,y_{r-1})\). For each \(i\), include \(y_i\) along with \(y_i^-\) if \(\sigma_i=1\), or with \(y_i^+\) if \(\sigma_i=0\). With one prefix point and two points per earlier triple, \(y_i\) gets rank \(2i+3\) (odd) when \(\sigma_i=1\) and \(2i+2\) (even) when \(\sigma_i=0\), so \(P_V(y_i)=\sigma_i\) regardless of later choices. Since every \(y_i\in V\), no \(h\in\grid\) agrees with \(P_V\) on \(V\).

\emph{Encoding the coordinate.} Split the remaining \(2q\) points of the block into consecutive pairs \((x_{i,0},x_{i,1})\), \(i\in[q]\), and set \(\Lambda_{i,c}=\chi_a(x_{i,c})\) for \(c\in\{0,1\}\). Consecutive change points carry opposite labels, so \(\Lambda_{i,0}\) and \(\Lambda_{i,1}\) differ in coordinate \(j\), and \(\Lambda\) is non-degenerate. Lemma~\ref{lem:table} supplies \(w\in\{0,1\}^q\) with \(F(\Lambda[w])=j\). Include \(p_i=x_{i,w_i}\) for each \(i\in[q]\). Exactly one prefix point, \(2r\) points from the triples, and \(i\) earlier selections precede \(p_i\). Its rank is therefore \(2r+i+2\).

The resulting size \(|V|\in\{1+2r+q,\,2+2r+q\}\) satisfies \(|V|\le 20r+2\le 80r\), and the decoder enters table mode, recovers \(a\) and \(\widehat j=j\) via~\eqref{eq:decode}, and outputs \(x\mapsto\ind\{x_j>a_j\}\), fitting \(S\). Resolving all choices by fixed orders gives a deterministic encoder.
\end{proof}

\clearpage
\section{A recursive bound for finite Ramsey numbers}\label{app:ramsey}

The following recursion gives a sufficient cutoff without using exact Ramsey numbers. Fix \(c\ge1\). Define \(F_{0,c}(b)=b\). Given \(F_{a,c}\), put
\[
 x_0=0,\qquad x_{m+1}=1+F_{a,c}(x_m),\qquad F_{a+1,c}(b)=x_{bc+1}.
\]
Here the sequence \((x_m)\) is defined afresh for each \(a,c\). We claim that
\[
 \rnum_a(b;c)\le F_{a,c}(b)\qquad(a,b\in\Nat).
\]
The assertion for \(a=0\) holds because \(\emptyset\) is the only subset of size \(0\). Suppose it holds at \(a\) for all target sizes. For a finite set \(E\), let \(\chi\) color \(\mathcal P_{a+1}(E)\) using a nonempty palette of at most \(c\) colors.

We claim, simultaneously for all such \(E\) and \(\chi\), that if \(|E|\ge x_m\), we can choose a set \(T\subseteq E\) of \(m\) elements and assign each element a color \(\gamma(v)\) so that
\[
   W\in\mathcal P_{a+1}(T)\quad\Longrightarrow\quad
   \chi(W)=\gamma(v)\ \text{for some }v\in W .
\]
We prove this claim by induction on \(m\). The case \(m=0\) is immediate. If \(|E|\ge x_{m+1}\), pick \(v\in E\). Color each \(a\)-set \(U\subseteq E\setminus\{v\}\) by \(\chi(U\cup\{v\})\). Since \(|E\setminus\{v\}|\ge F_{a,c}(x_m)\ge\rnum_a(x_m;c)\), the induction hypothesis on \(a\) gives a homogeneous \(x_m\)-element subset \(Y\subseteq E\setminus\{v\}\). Assign \(v\) its common color, or any palette color if \(x_m<a\). Apply the induction hypothesis on \(m\) to \(\chi|_{\mathcal P_{a+1}(Y)}\) to get an \(m\)-element set \(T_0\subseteq Y\), and put \(T=T_0\cup\{v\}\), keeping the colors on \(T_0\) and \(\gamma(v)\) at \(v\). Every \((a+1)\)-subset of \(T\) containing \(v\) has color \(\gamma(v)\), and all other sets satisfy the required property by induction.

Taking \(m=bc+1\), the pigeonhole principle gives at least \(b\) elements of \(T\) sharing an assigned color (as the palette has size at most \(c\)). Every \((a+1)\)-subset of a \(b\)-element subset \(Y\) of these elements has that color. This proves the induction step on \(a\). With \(q=4L+1\) from~\eqref{eq:cutoff}, the resulting sufficient bound is
\begin{equation}\label{eq:recursive}
 \ngrid(M,k)\le F_{Mq,c(M,q)}(2Mq).
\end{equation}
In particular, Theorem~\ref{thm:grid} holds with this recursive upper bound as the cutoff.

\section{Correspondence with the Lean~4 formalization}\label{app:lean}

The \href{https://github.com/changlongwu1993/stable-sample-compression}{companion repository} contains the Lean~4.19.0 formalization with mathlib~v4.19.0 \citep{Lean,Mathlib}. The module \lnm{Paper.lean} states the results using the definitions of Section~\ref{sec:model}. The module \lnm{Alignment.lean} checks intermediate statements in the notation of the paper. Table~\ref{tab:lean} gives entry points for the proofs.

\begin{table}[t]
\centering
\caption{Guide to the formalization. Names outside \texttt{Paper} and \texttt{Alignment} are relative to \texttt{Stable}.}\label{tab:lean}
\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical statement & Lean declaration(s)\\
\midrule
Theorem~\ref{thm:main} with~\eqref{eq:commoncut} & \texttt{Paper.separation\_at}, \texttt{Paper.separation}\\
Theorem~\ref{thm:grid} with~\eqref{eq:cutoff} & \texttt{Paper.grid\_at}, \texttt{Paper.grid}\\
Supports and messages & \texttt{Paper.messages\_iff}, \texttt{Paper.supports\_iff}\\
Proper schemes and~\eqref{eq:cross} & \texttt{Alignment.proper\_iff}, \texttt{Alignment.cross}\\
Appendix~\ref{app:ramsey} & \texttt{Ramsey.finite}, \texttt{Ramsey.number\_le}\\
Cutoffs~\eqref{eq:cutoff} and~\eqref{eq:recursive} & \texttt{Paper.gridCutoff\_formula}, \texttt{Paper.grid\_explicit}\\
Lemma~\ref{lem:product} and the color count & \texttt{FiniteOrder.product\_ramsey}, \texttt{FiniteOrder.count\_tables}\\
Alignment~\eqref{eq:meet} & \texttt{FiniteOrder.sync\_inc}, \texttt{FiniteOrder.sync\_at}\\
Lemma~\ref{lem:order} & \texttt{FiniteOrder.reduction}, \texttt{Paper.order\_reduction}\\
Transfer to integer coordinates & \texttt{FiniteOrder.local\_works}, \texttt{FiniteOrder.works\_rows}\\
Sample~\eqref{eq:Si} and separation~\eqref{eq:separate} & \texttt{mem\_encoded\_sample}, \texttt{Alignment.separate\_at}\\
Ties and cardinality & \texttt{Alignment.tied\_iff}, \texttt{Alignment.data\_card}\\
Equations~\eqref{eq:recover} and~\eqref{eq:member} & \texttt{Alignment.recover\_lab}, \texttt{Alignment.membership}\\
Lemma~\ref{lem:overlap} and the fixed predictor & \texttt{Alignment.encoded\_overlap}, \texttt{Alignment.rows\_alone}\\
Equation~\eqref{eq:gap} and Lemma~\ref{lem:flex} & \texttt{empty\_band}, \texttt{flexible}\\
Number of immovable coordinates & \texttt{Alignment.few\_immovable}\\
Translated copies and Lemma~\ref{lem:step} & \texttt{Fixed.translate}, \texttt{Alignment.slide\_encoding}, \texttt{Fixed.step}\\
Lemma~\ref{lem:flip} and contradiction & \texttt{Fixed.flip}, \texttt{final\_eq}, \texttt{local\_lower}, \texttt{grid\_lower\_at}\\
Lemma~\ref{lem:vc} and exact VC dimension & \texttt{Paper.shattering}, \texttt{exact\_dimension}\\
Common cutoff and growth rate & \texttt{lastBad\_spec}, \texttt{middle\_est}, \texttt{stable\_exponential\_at}\\
Middle layers and intermediate \(M\) & \texttt{Alignment.middle\_size}, \texttt{Alignment.between}\\
Labeled scheme with \(\beta\) bits & \texttt{Paper.labeled}\\
Propositions~\ref{prop:teaching} and~\ref{prop:prop} & \texttt{Paper.teaching}, \texttt{Paper.proper}\\
Proposition~\ref{prop:pure} and Lemma~\ref{lem:table} & \texttt{Paper.unlabeled}, \texttt{Coding.coordinate\_table}\\
Ranks in Figure~\ref{fig:packet} & \texttt{Coding.window}, \texttt{Coding.packet}, \texttt{Coding.read\_frame}\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Samples, predictors, and realizability.}
\lnm{Paper.X M N} is \lnm{Fin M} \(\to\) \lnm{Fin N}. Samples are finite sets of point--Boolean pairs. Fitting means that the prediction predicate holds at a sample point exactly when its label is \lnm{true}. The equivalence \lnm{Paper.realizable\_iff} identifies realizability by a cut \(t\le N\) with \lnm{Stable.Sep}.

\paragraph{Parameters and labeled examples.}
The internal set \lnm{Stable.rows k L i} consists of indices \((u,b)\) where \(u\) has nonnegative integer levels, satisfies the constraints of \(\levels\), and has \(u_i>0\). The map \lnm{Stable.lab L} sends this index to \((x^b(u),b)\). Accordingly,
\[
 S_i\quad\text{corresponds to}\quad\text{\lnm{Stable.data L (Stable.rows k L i)}} .
\]
The learner receives this image. The proof of \lnm{Stable.overlap} stores a support by its indices. Reading the label and recovering \(u\) by~\eqref{eq:recover} gives a bijection, so passing between the two representations preserves containment and cardinality. The statement \lnm{Alignment.encoded\_overlap} quantifies directly over supports and intermediate sets of labeled examples.

\paragraph{The finite Ramsey argument.}
In \lnm{Stable.FiniteOrder}, the type \lnm{Columns} with the condition \lnm{Increasing} represents a tuple of subsets by their increasing enumerations. A table is indexed by a function into \lnm{Option Bool} and a query. The three states are absence and the two possible labels. The identity \lnm{count\_tables} gives exactly \(c(M,q)\) in~\eqref{eq:ramsey}. The proof of \lnm{reduction} takes the lower \(q\) ranks in each \(Y_\ell\) to transfer supports by \lnm{Stable.works\_pull}.

The predicate \lnm{Coherent} is the two-placement assertion proved in Lemma~\ref{lem:order}. The maps \(\alpha,\beta\) in~\eqref{eq:meet} are \lnm{sync} applied to \((u,v)\) and \((v,u)\). A supremum over an empty finite set of natural numbers equals \(0\), matching the extra \(0\) in each maximum. The theorem \lnm{Paper.order\_reduction} transports the result to any finite linearly ordered \(D\) and proves \lnm{Paper.OrderInvariant}, namely~\eqref{eq:cmp} implying~\eqref{eq:order} on separated samples. Lean takes total maps and tests comparisons only on \(\dom S\cup\{z\}\). Every partial map in the paper can be extended arbitrarily elsewhere.

\paragraph{Integer coordinates for the shifts.}
To simplify integer arithmetic, Lean uses a learner (\lnm{Stable.Rule}) on \(\Int^M\) in the proof of the contradiction. Given the finite learner on \([q]^M\), \lnm{Stable.FiniteOrder.extend} predicts \(1\) exactly when some placement of the sample and query in \([q]^M\) preserves their comparisons and gives prediction \(1\). Composing placements with a comparison-preserving map or with its inverse on the configuration proves order invariance. Coherence makes the answer independent of the placement for a separated sample.

To transfer one support at \(S_i\) that works for every integer query, Lean uses \(q=4L+1\) and applies the following map in each coordinate
\[
 w(y)=\begin{cases}
 2+\max\{-2,y\} & y\le L,\\
 L+3 & L<y<3L,\\
 \min\{y,4L\} & y\ge3L .
 \end{cases}
\]
For \(L\ge2\) the map takes values in \([q]\) and preserves both directions of a strict comparison whenever at least one value lies in \([-1,L]\cup[3L,4L-1]\). Every entry of every sample point in \(S_i\) lies in these intervals. Hence \(w\) works on \(S_i\) and all its subsets together with any \emph{one} query. Two distinct queries never have to be compared to each other. The argument with a fixed embedding in Lemma~\ref{lem:order} now gives consistency and a support at each \(S_i\). These local guarantees and order invariance suffice for \lnm{Stable.local\_lower}. No global consistency guarantee on \(\Int^M\) is needed.

Lean translates encoded values directly. For every level \(s\) used in Lemma~\ref{lem:step}, including \(0\), \lnm{Alignment.slide\_encoding} shows that this translation gives \(e_a(g_\ell(s))\).

\paragraph{Stability.}
\lnm{Paper.Scheme M N k A} fixes the retention, message, and decoding functions before quantifying over samples. It requires containment, size at most \(k\), fitting, and equality of reconstructed functions on the whole grid as in~\eqref{eq:stability}. For a fixed learner \(\mathcal A\), \lnm{Paper.StableRule} requires that \(\mathcal A_S\) fit each realizable \(S\) and that \(\mathcal A\) have a support of size at most \(k\) at \(S\). The equivalences \lnm{Paper.supports\_iff} and \lnm{Paper.messages\_iff} cover singleton and general nonempty alphabets. The proper analogue \lnm{Alignment.proper\_iff} equates the scheme formulation with \lnm{Paper.ProperStable}, which requires proper predictions on realizable inputs.

\paragraph{Unrestricted compression, dimension, and teaching.}
\lnm{Paper.Pure} fixes the decoder before quantifying over samples and then chooses at most \(k\) sample locations. \lnm{Paper.OneWithBits} uses words of type \lnm{Fin b} \(\to\) \lnm{Bool} (\(b=\beta\)) and requires a proper output on every record. In either case, choosing one witness per sample gives a deterministic encoder. \lnm{Paper.Shatters} requires an indexed family of \(s\) points realizing every subset of \([s]\). Distinctness follows by \lnm{Stable.shatter\_injective}. \lnm{Paper.VC} requires shattering at \(d\) and at no larger size. Teaching is defined on distinct functions. \lnm{Paper.Recursive} teaches higher ranks first, and \lnm{Paper.Nonclashing} requires mutual consistency to imply equality.

\paragraph{Quantifiers and verification.}
In \lnm{Paper.separation\_at}, the cutoff \lnm{Stable.commonCutoff d} is given by~\eqref{eq:commoncut}. It is independent of \(k\), the learner, and the alphabet. The cutoff \lnm{Stable.gridCutoff M k} in \lnm{Paper.grid\_at} is the Ramsey expression~\eqref{eq:cutoff}. The theorem \lnm{Paper.gridCutoff\_le\_explicitSide} proves~\eqref{eq:recursive}. The predicate \lnm{Paper.Bounds M d k} states~\eqref{eq:bounds}. The proper lower bound reads \(M\le2k+1\). The teaching claims assert existence at size \(1\) and impossibility at \(0\). The unlabeled claims give a witness at \(80(d+1)\) and the implication \(\text{\lnm{Paper.Pure M N k}}\Rightarrow d\le k\).

With dependencies installed, \lnm{lake env python3 verify.py} rebuilds the 23 project modules and checks 94 axiom reports. The main theorems use only \lnm{propext}, \lnm{Classical.choice}, and \lnm{Quot.sound}. The formalization covers the finite statements in Table~\ref{tab:lean}. The asymptotic reformulations, the statistical motivation, and the literature comparisons, including the necessary grid size deduced from external results, lie outside its scope.
\end{document}